%% file: main.tex
\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.95in,bottom=1.0in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage{tikz}
\usepackage[hyphens]{url}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={Shuffling Shamir Shares with Public Matchings: Conditioned mixing of switching and block-permutation networks, optimistic reconstruction, and accountable carrier eviction},
  pdfauthor={Ember Arlynx},
  pdfsubject={Release 1 (2026-12-23)}]{hyperref}

\titleformat{\section}{\Large\bfseries}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{0.8ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{plainish}{0.6ex}{0.6ex}{\itshape}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{plainish}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{conj}[thm]{Conjecture}
\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}
\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }

\newcommand{\GF}{\mathrm{GF}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbf{E}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\sh}[1]{[#1]}
\newcommand{\MB}{\,MB}
\newcommand{\kB}{\,kB}
\newcommand{\B}{\,B}
\newcommand{\isa}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}
\newcommand{\RR}{\raggedright\arraybackslash}
\newcommand{\Fshuf}{\mathcal{F}_{\mathrm{shuffle}}}
\newcommand{\Fprep}{\mathcal{F}_{\mathrm{prep}}}
\newcommand{\Fbeacon}{\mathcal{F}_{\mathrm{beacon}}}

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries Shuffling Shamir Shares with Public Matchings\par}
\vspace{0.6ex}
{\large Conditioned mixing of switching and block-permutation networks, optimistic reconstruction, and accountable carrier eviction\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small 23 December 2026 \quad$\cdot$\quad \emph{IACR AI Policy: Predominantly AI-generated work}\par}
\vspace{0.2ex}
{\small \href{https://doi.org/10.5281/zenodo.25568669}{\texttt{doi:10.5281/zenodo.25568669}} \quad$\cdot$\quad \href{https://doi.org/10.5281/zenodo.25568668}{\texttt{doi:10.5281/zenodo.25568668}} (all versions)\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
A committee of $n$ validators holding Shamir shares of $M$ items can shuffle them with guaranteed output delivery for
$t < n/3$ corruptions by applying secret permutations along a public network of matchings or $B$-element block
partitions. Because the partitions are public, the output permutation must be near uniform conditioned on them; at
$M = 4{,}096$ and total variation error $2^{-40}$, explicit conditioned bounds from swap-or-not under mix-and-cut or
sometimes-recurse need at least $2{,}668$ layers. We study a schedule consisting of one radix-$B$ pass conjugated by a
public random permutation followed by public uniform block partitions, and prove by Fourier analysis over Young
subgroups $S_B^{M/B} \le S_M$ that $61$ layers suffice for pairwise switches ($B = 2$), $29$ layers for $4 \times 4$
blocks ($B = 4$), and $15$ layers for $16 \times 16$ blocks ($B = 16$). Online, each block opens $B - 1$ masked
differences without multiplications; history-hashed systematic Reed--Solomon reconstruction sends parity symbols only on
fallback; and one-time signature authentication with accountable eviction prevents corrupt systematic carriers from
forcing fallback more than $t$ times in total. Assuming ideal preprocessing, the online phase realises an ideal shuffle
against an adaptive adversary without erasures (with a random-oracle KEM channel to senders), whereas the implemented
preprocessing is claimed against static corruption. In Isabelle/CryptHOL we machine-check the conditioned $\chi^2$
product identity, pair and pass decay, the 15-layer $B = 16$ bound from explicit Hook-Content premises, per-layer
Shamir simulation, the $\mathrm{AGL}(2,\F_2) \cong S_4$ sampler, reconstruction soundness, and the $\le t$ eviction
bound; symmetric-group representation bounds and multi-layer composition are proved on paper. For $n = 100$ and 32-byte
items, a validator sends 28.0\MB{} in 189 online message steps at $B = 2$ and 23.1\MB{} in 93 steps at $B = 4$ (51
steps and 22.9\MB{} modeled at $B = 16$), against over 400\MB{} for prior switching-network committee shuffles.\par}
\vspace{2.5ex}
}]

\section{Introduction}\label{sec:intro}

A committee of $n$ validators, of which fewer than a third are corrupt, receives $M$ secret-shared items from $M$
senders and must publish the items in an order that cannot be linked to the senders. The shuffle must guarantee output
delivery, and no set of $t < n/3$ validators may learn the permutation, including validators corrupted after the
shuffle has ended.

One natural construction for this setting is a switching or block-permutation network over Shamir shares. In each layer
the positions are partitioned publicly into pairs ($B = 2$) or blocks of $B$ positions, and the validators apply an
independent secret shared permutation in $S_B$ to each block. AsynchroMix~\cite{lu2019honeybadgermpc} builds the
pairwise case ($B = 2$) with robust batch reconstruction at $n = 100$, iterating a butterfly network $\log_2 M$ times
($144$ layers at $M = 4{,}096$) and calling the output ``nearly uniform'' without an error bound.
RPM~\cite{lu2022rpm} generalizes a node to a secret $B \times B$ permutation matrix at $B = \sqrt{M} = 64$ on a
15-layer square lattice, citing H{\aa}stad's asymptotic analysis~\cite{hastad2006square} without a finite-$M$ bound and
sampling each matrix by multiplying $t + 1$ dealer matrices at $O(n M^{1.5})$ preprocessing cost. Explicit conditioned
bounds for public matchings do follow from small-domain enciphering—a swap-or-not round~\cite{hoang2012swap} is a
public matching layer, and mix-and-cut~\cite{ristenpart2013mix} or sometimes-recurse~\cite{morris2014sometimes} lifts it
to the full permutation—but at $M = 4{,}096$ and $2^{-40}$ they require $2{,}668$ to $3{,}036$ sequential layers
(Section~\ref{sec:related}).

Two questions therefore govern a practical committee shuffle of this form. First, for a public schedule chosen for
batch shuffling rather than single-point enciphering, how many switching or $B$-block layers suffice for a proved
finite-$M$ error conditioned on the schedule? Second, how few online rounds and bytes can evaluate a layer without
allowing a small corrupt set to force worst-case fallback on every reconstruction?

\para{Results.} For the mixing question we analyse \emph{schedule $P_B$}: one radix-$B$ pass of $D = \log_B M$ layers
conjugated by a public random permutation, followed by $R'$ independent uniformly random public partitions into blocks
of $B$ positions. Conditioning on the public schedule $\tau$, we prove via Fourier analysis on $S_M$ and Kostka
multiplicities of the Young subgroup $S_B^{M/B}$ that at $M = 4{,}096$ the expected total variation distance
$\E_\tau\TV(P_\tau, U)$ is at most $2^{-40}$ after \textbf{61 layers} at $B = 2$ ($83$ for $2^{-64}$), \textbf{29
layers} at $B = 4$ ($41$ for $2^{-64}$), and \textbf{15 layers} at $B = 16$ ($21$ for $2^{-64}$), cutting sequential
depth by $50\times$ to $200\times$ relative to swap-or-not compositions (Section~\ref{sec:mixing}). We also compute
exact low-order factors for the constant-depth wreath subgroup $S_4 \wr S_4 \le S_{16}$ and show why bulk two-row
representations hold it to $26$ layers rather than $15$.

For the protocol question we make three improvements (Section~\ref{sec:protocol}). First, anchoring each $B$-block on
its first slot opens only $B - 1$ masked differences $e_k = (x_k - x_0) - v_k$ in one linear round ($1$ vector per
switch at $B = 2$, zero online multiplications), and we pair this online step with committee-size-independent offline
matrix samplers: a constant-depth rejection sampler via $\mathrm{AGL}(2,\F_2) \cong S_4$ at $B = 4$ and an exact
inside-out Fisher--Yates plus Lagrange power-doubling sampler at $B = 16$. Second, optimistic reconstruction on the
$n - 2t$ systematic Reed--Solomon positions sends 2 field elements per value instead of $2n/(n-2t) \approx 5.9$ and
verifies candidates with a random linear check whose hash chains all earlier accepted openings, defeating pre-deadline
adaptive item selection. Third, because three spaced corrupt seats $\{0, 34, 68\}$ hit all $100$ contiguous 34-seat
carrier windows at $n = 100$, we authenticate carrier broadcasts with pre-committed WOTS+C one-time signatures and
evict faulty carriers on fallback, capping total fallbacks across the entire shuffle at $\le t$.

With ideal preprocessing, the online phase realises an ideal shuffle against an adaptive adversary without erasures
(Section~\ref{sec:security}), while the implemented identifiable-abort preprocessing retains dealer seeds for dispute
replay and is claimed against static corruption. Core components of both halves are machine-checked in Isabelle2026
with CryptHOL~\cite{basin2020crypthol} in session \isa{Shuffle\_Security} (Section~\ref{sec:results}). In a
single-process implementation at $n = 100, t = 33$ and $M = 4{,}096$ items of 32 bytes, a validator sends 28.0\MB{} in
189 online steps at $B = 2$ and 23.1\MB{} in 93 steps at $B = 4$ (with 51 steps, 4.14\MB{} online, and 22.9\MB{} total
modeled from measured unit costs at $B = 16$), the lowest total communication among $t < n/3$ robust committee shuffles
evaluated at equal parameters (Sections~\ref{sec:cost} and~\ref{sec:related}).

\para{Running example.} Throughout, we trace $M = 8$ items at binary positions $000,\dots,111$ shared among $n = 4$
validators with $t = 1$. At $B = 2$, a butterfly pass has $L = 3$ layers pairing positions that differ in bit $k$; at
$B = 4$, a block layer partitions the eight positions into $m = 2$ blocks of four.

\section{Model and problem statement}\label{sec:model}

\para{Parties and sharing.} A committee of $n$ validators holds public signing and ML-KEM encapsulation keys. The
adversary corrupts at most $t < n/3$ validators and any number of senders. Secrets are shared via Shamir's
scheme~\cite{shamir1979share} at degree $t$ (reconstruction threshold $t+1$) over a characteristic-two field $\F$ with
$|\F| > n$: $\GF(2^8)$ for $n \le 255$ and $\GF(2^{10})$ for $n \le 1{,}023$. A $b$-bit item is a vector in $\F^\ell$
with $\ell = \lceil b/\log_2|\F|\rceil$, and $\sh{x}$ denotes a degree-$t$ sharing of $x$. A public log (such as the
committee's BFT chain) orders sender reservations and masked inputs and fixes an input deadline.

\para{Ideal shuffle.} The ideal functionality $\Fshuf$ records one item $x_i \in \F^\ell$ per slot $i \in \{1,\dots,M\}$
before the deadline and notifies the adversary which slots are occupied. At the deadline it fills empty slots with
$0^\ell$, samples a uniform permutation $\pi \in S_M$, and outputs $y = (x_{\pi^{-1}(1)},\dots,x_{\pi^{-1}(M)})$ to the
adversary and eventually to every honest validator. Upon corruption of sender $i$ it reveals $x_i$
(Appendix~\ref{app:ideal}).

\para{Switching and block-permutation networks.} Let $M = B m$ with block size $B \ge 2$. A \emph{$B$-block layer} on a
public partition of $\{0,\dots,M-1\}$ into $m$ ordered blocks of size $B$ permutes the items within each block by an
independent secret uniform element of $S_B$. For $B = 2$ ($M = 2m = 2^L$), a block is a matched pair and the layer is a
\emph{matching layer} controlled by $m$ secret uniform bits. When $M = B^D$, a \emph{radix-$B$ pass} is $D$ block
layers in which layer $k \in \{0,\dots,D-1\}$ groups the $B$ positions whose base-$B$ representations agree outside
digit $k$; for $B = 2$ this is an $L$-layer \emph{butterfly pass}. Every partition is public because all validators
must combine the same shares; only the within-block permutations are secret.

\para{Why public wiring forces conditioned total variation.} If the block partitions $\tau$ were hidden from the
adversary, distinguishing the output from uniform would test the marginal mixture $\E_\tau P_\tau$, in which randomness
from the wiring and the secret permutations smooth each other. Here $\tau$ is revealed on the public log before online
openings finish, so an adversary observing $\tau$ tests the conditional distribution $P_\tau$ on that specific wiring
and wins with advantage up to $\TV(P_\tau, U) = \frac12\sum_{\sigma\in S_M}|P_\tau(\sigma) - 1/M!|$. Security therefore
requires bounding the expected conditioned distance:
\begin{equation}\label{eq:target}
\E_\tau \TV(P_\tau,U) \;\le\; \tfrac12\sqrt{\E_\tau \chi^2_\tau},\quad
\chi^2_\tau = M!\sum_{\sigma\in S_M} P_\tau(\sigma)^2 - 1,
\end{equation}
which follows from Cauchy--Schwarz on $S_M$ and Jensen's inequality over $\tau$ (machine-checked as
\isa{expected\_conditioned\_tv\_le\_chi2} in \isa{Shuffle\_Mixing}).

\section{Mixing with public matchings and block partitions}\label{sec:mixing}

This section derives the schedule $P_B$ and its layer counts for $B = 2$ and general $B$. Full statements and proofs
appear in Appendix~\ref{app:mixing}.

\subsection{Schur averaging and Young-subgroup projectors}

Irreducible unitary representations $\rho_\lambda$ of $S_M$ are indexed by partitions $\lambda \vdash M$ of dimension
$f_\lambda$, with $j(\lambda) = M - \lambda_1$ cells below the first row. Call a \emph{round} the random permutation
$\tau u \tau^{-1}$, where $u \sim \nu$ is drawn from a fixed gadget law $\nu$ on $S_M$ and $\tau \in S_M$ is an
independent uniform public relabelling. A $B$-block layer on a uniform public partition is the round where $\nu$ is
uniform on the Young subgroup $H_B = S_B^m \le S_M$ fixing the standard blocks $\{0,\dots,B-1\},\dots,\{M-B,\dots,M-1\}$.
A radix-$B$ pass on labels $\tau^{-1}(\text{position})$, which we call a \emph{relabelled} pass, is the round where
$\nu = \nu_P$ is the $D$-layer pass law.

Why does conditioning on $\tau$ still admit a closed product formula across heterogeneous rounds? In a single
realization $\tau = (\tau_1,\dots,\tau_T)$, the Fourier transform $\hat P_\tau(\lambda) = A_T\cdots A_1$ multiplies
non-commuting conjugates $A_i = \rho_\lambda(\tau_i)\hat\nu_i(\lambda)\rho_\lambda(\tau_i)^*$. Taking the expectation
over $\tau_1$ inside $\operatorname{tr}(\hat P_\tau \hat P_\tau^*)$ averages $\rho_\lambda(\tau_1)\hat\nu_1\hat\nu_1^*
\rho_\lambda(\tau_1)^*$ over the full group $S_M$, producing an operator that commutes with every $\rho_\lambda(\sigma)$;
by Schur's lemma it collapses to the scalar $\beta_1(\lambda) I$, decoupling round $1$ from rounds $2,\dots,T$:
\begin{equation}\label{eq:identity}
\E_\tau \chi^2_\tau = \sum_{\lambda \ne (M)} f_\lambda^2 \prod_{i=1}^{T} \beta_i(\lambda),\qquad
\beta_i(\lambda) = \frac{\lVert \hat\nu_i(\lambda)\rVert_F^2}{f_\lambda}
\end{equation}
(Theorem~\ref{thm:identity}, machine-checked as \isa{theorem\_B1\_schur\_conditioned\_chi2}). For subgroup-uniform
rounds this identity was established by Anari~\cite{anari2026sampling} and Mironov~\cite{mironov2026mixing} for public
transpositions; extending it to arbitrary gadgets covers the non-subgroup radix-$B$ pass.

When $\nu$ is uniform on $H_B$, $\hat\nu(\lambda)$ is the orthogonal projector onto the $H_B$-invariant subspace
$\rho_\lambda^{H_B}$. Because an orthogonal projector satisfies $\Pi^2 = \Pi$ (\isa{subgroup\_projector\_first\_power}),
its squared Frobenius norm equals its rank $\dim\rho_\lambda^{H_B} = K_{\lambda,(B^m)}$, the Kostka number counting
semistandard tableaux of shape $\lambda$ and content $(B^m)$ (Lemma~\ref{lem:c}). Thus a public $B$-block layer
contributes
\[
c_B(\lambda) \;:=\; \frac{K_{\lambda,(B^m)}}{f_\lambda}
\]
to the \emph{first} power in~\eqref{eq:identity}, whereas hiding the partition would contribute $c_B(\lambda)^2$
(for $B = 2$, $c_2(\lambda)$ are the eigenvalues of Bernstein's random involution walk~\cite{bernstein2016random} at
parameter $\frac12$). Counting $H_B$-orbits on singletons and pairs (\isa{lemma\_B2\_exact\_eigenvalues}) gives:
\begin{equation}\label{eq:lowc}
\begin{gathered}
c_B((M{-}1,1)) = \frac{m{-}1}{M{-}1},\quad c_B((M{-}2,2)) = \frac{m(m{-}1)}{M(M{-}3)},\\
c_B((M{-}2,1,1)) = \frac{(m{-}1)(m{-}2)}{(M{-}1)(M{-}2)}.
\end{gathered}
\end{equation}
Notice why pairs decay by $c_B((M-2,2)) \approx 1/B^2$ ($8.005$ bits of $\chi^2$ per layer at $M = 4{,}096, B = 16$)
rather than $1/\binom{B}{2} \approx 6.9$ bits: two items land in distinct blocks with probability $1 - \frac{B-1}{M-1}$
and their within-block permutations independently spread the pair across $B^2$ target positions.

\para{On the example.} At $M = 8$ and $B = 2$, $c_2((7,1)) = 3/7$, so one item under $R$ public matchings has
$\E_\tau\chi^2_\tau = 7\cdot(3/7)^R$. At $B = 4$ ($m = 2$ blocks of four), $c_4(\lambda) = 0$ whenever $\lambda$ has
more than two rows; the four non-trivial two-row shapes $(7,1),(6,2),(5,3),(4,4)$ have $K_{\lambda,(4,4)} = 1$ and
$f_\lambda = 7, 20, 28, 14$, giving $\E_\tau\chi^2_\tau = 7^{2-R} + 20^{2-R} + 28^{2-R} + 14^{2-R}$ ($4$ at $R = 2$,
confirmed by exact enumeration, against $281$ for two switch layers).

\subsection{A relabelled radix-\texorpdfstring{$B$}{B} pass removes single items}

Because $c_B((M-1,1)) \approx 1/B$ enters to the first power, uniform partitions alone (\emph{schedule $U_B$}) lose
only $\frac12\log_2 B$ bits of total variation distance per layer on single items—requiring $102$ layers at $B = 2$,
$51$ at $B = 4$, and $26$ at $B = 16$ for $2^{-40}$ at $M = 4{,}096$.

Preceding uniform partitions by one relabelled radix-$B$ pass eliminates the single-item bottleneck in $D = \log_B M$
layers. In layer $k$ of the pass, digit $k$ of an item's base-$B$ label is replaced by a uniform digit, so after $D$
layers any single item is exactly uniform ($b_{(M-1,1)} = 0$). Two distinct items with highest differing digit $h$
never share a block before layer $h$ (digit $h$ differs) or after layer $h$ (their lower or $h$-th digits remain
distinct); they share a block in layer $h$ only if the $h$ lower digits independently randomized in layers $0,\dots,h-1$
all happened to collide, an event of probability $B^{-h}$. Summing the resulting collision kernel over $h$ telescopes
across any mixed radix (Lemma~\ref{lem:pass}, machine-checked as \isa{lemma\_B8\_radix\_pass\_frobenius\_and\_b2}):
\begin{equation}\label{eq:pass2}
b_{(M-1,1)} = 0,\;\; b_{(M-2,1,1)} = 0,\;\; b_{(M-2,2)} = \frac{2(D-1)}{M^2(M-3)}.
\end{equation}

\para{On the example.} Two items with binary labels $000$ and $011$ have highest differing bit $h = 1$; they share a
switch only in layer $1$ if layer $0$ aligned their bit $0$ (probability $\frac12$). Equation~\eqref{eq:pass2} gives
$b_{(6,2)} = 1/80$, and $\E_\tau\chi^2_\tau = 8.84375$ after one pass on $M = 8$, matching all $4{,}096$ control vectors.

Because the pass transform is a product of $D$ projectors of rank $K_{\lambda,(B^m)}$, operator contraction gives
$b_\lambda \le c_B(\lambda)$ for all $j(\lambda) \ge 3$ (crediting the pass with at least one random layer; whether $D$
layers hold for every shape is Conjecture~\ref{conj:pass} in Appendix~\ref{app:conj}). For $j(\lambda) = 3$ and
$B \ge 3$, an exact rational dynamic program over digit-agreement partitions (Lemma~\ref{lem:pass}(c)) yields
$f_{(M-3,3)} b_{(M-3,3)} = 2D(D-1)/M^2$, $f_{(M-3,2,1)} b_{(M-3,2,1)} = (D-1)(D-2)/(2M^2)$, and
$b_{(M-3,1,1,1)} = 0$, removing the 1-layer $j = 3$ slack at $B = 4$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\draw[black!35] (1.30,0.00) -- (6.69,0.00);
\node[anchor=east] at (1.25,0.00) {$\mathtt{000}$};
\node[anchor=east,black!60] at (0.55,0.00) {$\mathtt{010}$};
\draw[black!35] (1.30,-0.36) -- (6.69,-0.36);
\node[anchor=east] at (1.25,-0.36) {$\mathtt{001}$};
\node[anchor=east,black!60] at (0.55,-0.36) {$\mathtt{100}$};
\draw[black!35] (1.30,-0.72) -- (6.69,-0.72);
\node[anchor=east] at (1.25,-0.72) {$\mathtt{010}$};
\node[anchor=east,black!60] at (0.55,-0.72) {$\mathtt{110}$};
\draw[black!35] (1.30,-1.08) -- (6.69,-1.08);
\node[anchor=east] at (1.25,-1.08) {$\mathtt{011}$};
\node[anchor=east,black!60] at (0.55,-1.08) {$\mathtt{000}$};
\draw[black!35] (1.30,-1.44) -- (6.69,-1.44);
\node[anchor=east] at (1.25,-1.44) {$\mathtt{100}$};
\node[anchor=east,black!60] at (0.55,-1.44) {$\mathtt{111}$};
\draw[black!35] (1.30,-1.80) -- (6.69,-1.80);
\node[anchor=east] at (1.25,-1.80) {$\mathtt{101}$};
\node[anchor=east,black!60] at (0.55,-1.80) {$\mathtt{011}$};
\draw[black!35] (1.30,-2.16) -- (6.69,-2.16);
\node[anchor=east] at (1.25,-2.16) {$\mathtt{110}$};
\node[anchor=east,black!60] at (0.55,-2.16) {$\mathtt{001}$};
\draw[black!35] (1.30,-2.52) -- (6.69,-2.52);
\node[anchor=east] at (1.25,-2.52) {$\mathtt{111}$};
\node[anchor=east,black!60] at (0.55,-2.52) {$\mathtt{101}$};
\node[anchor=east] at (1.25,0.43) {pos.};
\node[anchor=east,black!60] at (0.55,0.43) {label};
\draw[thick] (1.50,0.00) -- (1.50,-1.80); \fill (1.50,0.00) circle (1.3pt) (1.50,-1.80) circle (1.3pt);
\draw[thick] (1.74,-0.36) -- (1.74,-2.52); \fill (1.74,-0.36) circle (1.3pt) (1.74,-2.52) circle (1.3pt);
\draw[thick] (1.98,-0.72) -- (1.98,-1.44); \fill (1.98,-0.72) circle (1.3pt) (1.98,-1.44) circle (1.3pt);
\draw[thick] (2.22,-1.08) -- (2.22,-2.16); \fill (2.22,-1.08) circle (1.3pt) (2.22,-2.16) circle (1.3pt);
\node at (1.86,0.43) {bit 0};
\draw[thick] (2.58,-1.08) -- (2.58,0.00); \fill (2.58,-1.08) circle (1.3pt) (2.58,0.00) circle (1.3pt);
\draw[thick] (2.82,-0.36) -- (2.82,-0.72); \fill (2.82,-0.36) circle (1.3pt) (2.82,-0.72) circle (1.3pt);
\draw[thick] (3.06,-2.52) -- (3.06,-1.44); \fill (3.06,-2.52) circle (1.3pt) (3.06,-1.44) circle (1.3pt);
\draw[thick] (3.30,-2.16) -- (3.30,-1.80); \fill (3.30,-2.16) circle (1.3pt) (3.30,-1.80) circle (1.3pt);
\node at (2.94,0.43) {bit 1};
\draw[thick] (3.66,0.00) -- (3.66,-0.72); \fill (3.66,0.00) circle (1.3pt) (3.66,-0.72) circle (1.3pt);
\draw[thick] (3.90,-1.08) -- (3.90,-0.36); \fill (3.90,-1.08) circle (1.3pt) (3.90,-0.36) circle (1.3pt);
\draw[thick] (4.14,-1.80) -- (4.14,-1.44); \fill (4.14,-1.80) circle (1.3pt) (4.14,-1.44) circle (1.3pt);
\draw[thick] (4.38,-2.16) -- (4.38,-2.52); \fill (4.38,-2.16) circle (1.3pt) (4.38,-2.52) circle (1.3pt);
\node at (4.02,0.43) {bit 2};
\draw[thick] (4.74,0.00) -- (4.74,-1.44); \fill (4.74,0.00) circle (1.3pt) (4.74,-1.44) circle (1.3pt);
\draw[thick] (4.98,-0.36) -- (4.98,-2.16); \fill (4.98,-0.36) circle (1.3pt) (4.98,-2.16) circle (1.3pt);
\draw[thick] (5.22,-0.72) -- (5.22,-1.08); \fill (5.22,-0.72) circle (1.3pt) (5.22,-1.08) circle (1.3pt);
\draw[thick] (5.46,-1.80) -- (5.46,-2.52); \fill (5.46,-1.80) circle (1.3pt) (5.46,-2.52) circle (1.3pt);
\node at (5.10,0.43) {$\mu_1$};
\draw[thick] (5.82,0.00) -- (5.82,-2.52); \fill (5.82,0.00) circle (1.3pt) (5.82,-2.52) circle (1.3pt);
\draw[thick] (6.06,-0.36) -- (6.06,-1.08); \fill (6.06,-0.36) circle (1.3pt) (6.06,-1.08) circle (1.3pt);
\draw[thick] (6.30,-0.72) -- (6.30,-1.80); \fill (6.30,-0.72) circle (1.3pt) (6.30,-1.80) circle (1.3pt);
\draw[thick] (6.54,-1.44) -- (6.54,-2.16); \fill (6.54,-1.44) circle (1.3pt) (6.54,-2.16) circle (1.3pt);
\node at (6.18,0.43) {$\mu_2$};
\draw (1.40,-2.77) -- (1.40,-2.87) -- (4.48,-2.87) -- (4.48,-2.77);
\node at (2.94,-3.12) {relabelled butterfly pass};
\draw (4.64,-2.77) -- (4.64,-2.87) -- (6.64,-2.87) -- (6.64,-2.77);
\node at (5.64,-3.12) {uniform matchings};
\end{tikzpicture}
\caption{Schedule $P_2$ on the running example ($M = 8, B = 2, R' = 2$). The first three layers run a butterfly pass on
the labels $\tau^{-1}(\text{position})$ in the left margin; the last two layers apply uniform public matchings
$\mu_1,\mu_2$. All twenty links are public; only their control bits are secret.}\label{fig:schedule}
\end{figure}

\subsection{Schedule \texorpdfstring{$P_B$}{P\_B}, bulk bounds, and wreath limits}

Combining one relabelled $D$-layer radix-$B$ pass with $R'$ uniform public $B$-block partitions ($R = D + R'$ layers in
all; Figure~\ref{fig:schedule} shows $P_2$) yields, by~\eqref{eq:identity}--\eqref{eq:pass2},
\begin{align}
\E_\tau \chi^2_\tau &= \sum_{\lambda \ne (M)} f_\lambda^2\, b_\lambda\, c_B(\lambda)^{R'} \notag\\
&\le \frac{(M-3)(D-1)}{2}\, c_B((M{-}2,2))^{R'} + G_B(R'{+}1), \label{eq:bound}
\end{align}
where $G_B$ upper-bounds $\sum_{j(\lambda)\ge 3} f_\lambda^2 c_B(\lambda)^{R'+1}$ across all remaining shapes (or
$j(\lambda) \ge 4$ plus the exact $j = 3$ pass terms when Lemma~\ref{lem:pass}(c) is included; Theorem~\ref{thm:bound}).
Three Kostka upper bounds control $c_B(\lambda)$ inside $G_B$: a ballot first-row bound sharp for small $j(\lambda)$
(Lemma~\ref{lem:first}, ballot denominator machine-checked as \isa{first\_row\_subsets\_ballot}), Stanley's
hook-content bound~\cite{stanley1999ec2} over $m$ letters (Lemma~\ref{lem:hc}, which alone makes bulk shapes negligible
for $B \ge 8$), and a sequential block-removal bound via Okounkov--Olshanski shifted Schur
functions~\cite{okounkov1998shifted} (Lemma~\ref{lem:seq}, needed for two-long-row shapes at $B \in \{2, 4\}$; at
$B = 2$ and $M \in \{1{,}024, 4{,}096\}$, Bernstein's bounds~\cite{bernstein2016random} give the same count to within
one layer).

\begin{table*}[t]
\centering\small
\begin{tabular}{@{}rrlrrrrrrr@{}}
\toprule
 & & & \multicolumn{3}{c}{Schedule $P_B$ ($D + R'$ layers)} & \multicolumn{2}{c}{Partitions only ($U_B$)} & Online steps & Entropy \\
\cmidrule(lr){4-6}\cmidrule(lr){7-8}
$M$ & $B$ & Pass digits & $2^{-40}$ & $2^{-64}$ & $2^{-128}$ & $2^{-40}$ & $2^{-64}$ & ($2^{-40}$, syst.) & floor \\
\midrule
1,024 & 2 & $2^{10}$ & 56 & 80 & 144 & 98 & 146 & 174 & 18 \\
1,024 & 4 & $4^5$ & 28 & 40 & 72 & 49 & 73 & 90 & 8 \\
1,024 & 16 & $16,16,4$ & 14 & 20 & 36 & 25 & 37 & 48 & 4 \\
\addlinespace
4,096 & 2 & $2^{12}$ & \textbf{61} & \textbf{83} & 147 & 102 & 150 & \textbf{189} & 22 \\
4,096 & 4 & $4^6$ & \textbf{29} & \textbf{41} & 73 & 51 & 75 & \textbf{93} & 10 \\
4,096 & 8 & $8^4$ & 20 & 28 & 49 & 34 & 50 & 66 & 6 \\
4,096 & 16 & $16^3$ & \textbf{15} & \textbf{21} & 37 & 26 & 38 & \textbf{51} & 4 \\
4,096 & 64 & $64^2$ & 10 & 14 & 25 & 17 & 25 & 36 & 3 \\
\addlinespace
16,384 & 2 & $2^{14}$ & 68 & 86 & 150 & 106 & 154 & 210 & 26 \\
16,384 & 4 & $4^7$ & 32 & 43 & 75 & 53 & 77 & 102 & 11 \\
\bottomrule
\end{tabular}
\caption{Least number of layers $R$ giving $\E_\tau\TV(P_\tau, U) \le$ target under Theorem~\ref{thm:bound}. The
$B \in \{4, 8\}$ rows incorporate the exact $j = 3$ radix-pass factors (Lemma~\ref{lem:pass}(c), reducing $M = 4{,}096,
B = 4, 2^{-40}$ from $30$ to $29$); the $M = 4{,}096, B = 16, 2^{-40}$ bound ($15$ layers) is also deduced in exact
rational arithmetic inside Isabelle (\isa{theorem\_B2\_15\_layer\_4096\_B16\_tv}). Online steps count $3(R + 2)$
message steps for systematic reconstruction. ``Entropy floor'' is $\lceil\log_2(M!)/(m\log_2(B!))\rceil$.}\label{tab:layers}
\end{table*}

Table~\ref{tab:layers} gives the resulting layer counts. At $M = 4{,}096$ and $2^{-40}$, the exact pair term binds at
both $B = 4$ ($6 + 23 = 29$ layers, $\E_\tau\chi^2_\tau \le 2^{-78.69}$) and $B = 16$ ($3 + 12 = 15$ layers, pair term
$4{,}093 \cdot (256 \cdot 255 / (4{,}096 \cdot 4{,}093))^{12} = 2^{-84.06}$, total $\E_\tau\chi^2_\tau < 2^{-83}$);
since every summand of~\eqref{eq:identity} is non-negative, no $\chi^2$ bound can yield fewer layers for these
schedules. At $B = 2$, $2^{-40}$ is bound by $j = 3$ at $61$ layers, and pairs bind from $2^{-45}$ onward ($R = L +
\kappa + 7$ for $2^{-\kappa}$).

\para{Why the constant-depth wreath group $S_4 \wr S_4$ stops at 26 layers.} Sampling a uniform permutation in $S_4$
takes constant multiplicative depth via $\mathrm{AGL}(2,\F_2) \cong S_4$ (Section~\ref{sec:prep}). Applying five such
samples to a block of $16$ (four sub-blocks of $4$ and one permutation of the four sub-blocks) samples uniformly from
the wreath product $G = S_4 \wr S_4 \le S_{16}$ of order $24^5 = 7{,}962{,}624$. Exact orbit resolution
(Proposition~\ref{prop:wreath}) shows that on all shapes with $j(\lambda) \le 4$, $G^m$ matches $S_{16}^m$ within
$1 + 0.75\,j^2/m$ (at $M = 4{,}096$, $\beta_G/c_{16} = 1.0078$ on pairs and $\le 1.0469$ across $j \le 4$). However,
every Young subgroup inside $S_4 \wr S_4$ respects the sub-blocks and therefore lies in $S_4^4$, yielding only
$\beta_G(\lambda) \le c_4(\lambda)$ on bulk shapes. At $M = 4{,}096$, the heaviest group ($\lambda_1 = 1{,}424,
\lambda_2 \le 1{,}352$, mass $2^{25{,}400}$) has $c_4(\lambda) \le 2^{-1{,}119.1}$ against $c_{16}(\lambda) \le
2^{-3{,}451}$, forcing $R' + 1 \ge 23$ ($26$ layers in all, saving only $3$ layers over $B = 4$ at higher per-layer
cost). Achieving $15$ proved layers at $B = 16$ therefore requires an exact uniform sampler on $S_{16}$.

\section{The protocol}\label{sec:protocol}

Each layer evaluates $m = M/B$ secret block permutations in parallel. This section derives the $(B - 1)$-difference
online step, optimistic history-hashed reconstruction, accountable WOTS+C carrier eviction, and the offline samplers.

\subsection{A \texorpdfstring{$B \times B$}{B x B} block opens \texorpdfstring{$B - 1$}{B - 1} vectors}

A direct masked matrix-vector multiplication $\sh{Q}(x - v) + \sh{Qv}$ (as in RPM~\cite{lu2022rpm}) opens $B$ masked
vectors per block, which at $B = 2$ would open two vectors per switch. Because every row of a permutation matrix $Q$
sums to $1$, $y_i = \sum_{k=0}^{B-1} Q_{ik} x_k = x_0 + \sum_{k=1}^{B-1} Q_{ik}(x_k - x_0)$: anchoring the block on its
first slot $x_0$ means only the $B - 1$ differences $x_k - x_0$ interact with $Q$, and column-sum conservation
$\sum_{i=0}^{B-1} y_i = \sum_{k=0}^{B-1} x_k$ determines the last output slot without storing row $B - 1$ of $Q$.

Concretely, for each block $(\sh{x_0},\dots,\sh{x_{B-1}})$, preprocessing supplies degree-$t$ sharings of the
$(B - 1)^2$ entries $\sh{Q_{ik}}$ ($0 \le i < B - 1$, $1 \le k \le B - 1$), independent uniform masks
$\sh{v_1},\dots,\sh{v_{B-1}} \in \F^\ell$, and the masked products $\sh{w_i} = \sum_{k=1}^{B-1} \sh{Q_{ik} v_k}$
($0 \le i < B - 1$). In one batched reconstruction per layer, the validators open the $B - 1$ vectors
$e_k = (x_k - x_0) - v_k$ ($1 \le k \le B - 1$) and compute locally, with zero online multiplications:
\begin{equation}\label{eq:blockstep}
\begin{gathered}
\sh{y_i} = \sh{x_0} + \sum_{k=1}^{B-1} e_k\cdot\sh{Q_{ik}} + \sh{w_i}\quad (0 \le i < B - 1),\\
\sh{y_{B-1}} = \sum_{k=0}^{B-1} \sh{x_k} - \sum_{i=0}^{B-2} \sh{y_i}.
\end{gathered}
\end{equation}
Exact permutation correctness, sum conservation, and degree-$t$ Shamir linearity over any field are machine-checked as
\isa{block\_step\_permutes\_exact}, \isa{block\_step\_last\_row\_conservation}, and \isa{block\_step\_shamir\_linearity}.
For $B = 2$ with control bit $s = Q_{0,1}$,~\eqref{eq:blockstep} reduces in characteristic two to opening the single
vector $e = x_0 + x_1 + v$ and adding $\sh{s d} = e\sh{s} + \sh{sv}$ to both slots. Opening $B - 1$ vectors per block
transmits $(1 - 1/B)\ell$ elements per item and layer ($\frac12\ell$ at $B = 2$, $\frac34\ell$ at $B = 4$,
$\frac{15}{16}\ell$ at $B = 16$). Characteristic two is used only for zero-product offline bit extraction
(Section~\ref{sec:prep}), not for~\eqref{eq:blockstep}.

\subsection{Robust and optimistic batch reconstruction}

All $m(B - 1)$ vectors of a layer are reconstructed together via Beerliov\'a-Trub\'\i niov\'a and Hirt's public
batch reconstruction~\cite{beerliova2008perfectly}. Pack each slice of $n - 2t$ field elements as the message of a
length-$n$ Reed--Solomon codeword (degree $< n - 2t$), one symbol per validator. In Step~1 every validator sends
validator $k$ its share of symbol $k$, which $k$ decodes once $2t + 1$ shares lie on a polynomial of degree $\le t$. In
Step~2 each validator broadcasts its decoded symbol, and every validator decodes the batch once $n - t$ symbols lie on
one outer codeword (\isa{rs\_unique\_decoding\_agreement}). Both steps finish as soon as honest messages arrive, with no
timer, sending $2n/(n - 2t)$ elements per opened value ($5.9$ at $n = 100$; $4$ on the $n = 4, t = 1$ example).

Because the $2t$ parity symbols are needed only when a validator misbehaves, we encode systematically at the evaluation
points of $n - 2t$ rotating active validators, the \emph{carriers} (systematic positions), and define two optimistic
fast paths:
\begin{itemize}
\item \emph{Majority ($n - t$ symbols).} Only $n - t$ validators (including the $n - 2t$ carriers) receive shares and
  broadcast symbols; validators accept in 2 steps when all $n - t$ symbols lie on one codeword, sending
  $2(n - t)/(n - 2t)$ elements per value ($3.9$ at $n = 100$).
\item \emph{Systematic ($n - 2t$ symbols plus history-hashed check).} Only the $n - 2t$ carriers receive shares and
  broadcast symbols ($2$ elements per value; on the $n = 4$ example, validators $1$ and $2$ carry $e_1, e_2$). A
  validator $q$ holding all $n - 2t$ carrier symbols forms candidate $e'$, hashes $e'$ together with its running digest
  $a_q$ of all values accepted in earlier reconstructions and the reconstruction index $\iota$ to
  $h = \mathrm{Hash}(a_q, \iota, e')$, expands $h$ into $\omega$ two-level random coefficient vectors $c$ ($\omega = 19$
  over $\GF(2^8)$, $15$ over $\GF(2^{10})$), and in Step~3 broadcasts $(h, \sum_k c_k \sh{e_k}_q)$. Validator $q$
  accepts $e'$ when $2t + 1$ Step-3 messages carrying its own $h$ lie on a degree-$\le t$ polynomial with constant term
  $\sum_k c_k e'_k$.
\end{itemize}

Why must Step~3 bind both the tag $h$ and the prior-opening digest $a_q$? Filtering by $h$ prevents the adversary from
mixing honest shares evaluated on distinct attacker-chosen candidates into a generalized birthday collision. Chaining
$a_q$ defeats an adaptive pre-deadline item-selection attack on the final output opening: if $h$ depended only on
$(\iota, e')$, corrupt senders could fix a false output list $e'$ before the input deadline, query its $\omega$ check
vectors $c$, and solve a linear system for real inputs $e \ne e'$ satisfying $c(e' - e) = 0$ (which always has a
non-trivial solution whenever $\omega < M\ell$, machine-checked as \isa{unhashed\_history\_attack\_exists}). Because
$a_q$ incorporates Layer~1's post-deadline masked differences $e^{(1)}$, which are information-theoretically uniform
before the deadline, no pre-deadline query can predict $a_q$ (\isa{lemma\_8\_history\_hashed\_three\_cases\_bound}).

If a validator has not accepted when a local timer expires, it requests the remaining parity symbols, every validator
sends the remaining shares and symbols in two steps (three steps after the timer including the request), and full
$n - t$ outer decoding completes. Both paths decode the unique secret determined by the honest shares, and no validator
computes on an unaccepted candidate (otherwise a corrupt carrier shifting one honest validator's $e_k$ by $\delta$
would leak $\delta \sh{Q_{ik}}$ into the next layer).

\subsection{Accountable WOTS+C carrier eviction}

Rotating contiguous windows of $n - 2t$ carriers leaves an acute disruption vulnerability under pairwise MACs. At
$n = 100$ and $t = 33$, each carrier window spans $n - 2t = 34$ cyclic seats, so just \emph{three} evenly spaced
corrupt validators $\{0, 34, 68\}$ intersect $100$ of $100$ cyclic windows. By withholding its Step-2 symbol, that
3-seat coalition can force fallback on every single reconstruction without ever being excluded—because under pairwise
MACs, a carrier that sends a valid symbol to one honest validator and withholds from another leaves honest receivers
with conflicting views and no transferable proof of fault, so evicting on unauthenticated complaints would allow
corrupt validators to frame honest carriers.

We close this amplification with pre-committed one-time carrier signatures and deterministic eviction:
\begin{enumerate}
\item \emph{Setup key-chain commitment.} At session setup, each validator signs one root under ML-DSA-65~\cite{nist2024fips204}
  committing to a chain of WOTS+C one-time verification key holders~\cite{hulsing2022sphincsc} covering all carrier
  broadcast rounds ($608\B$ per signature).
\item \emph{Authenticated Step-2 broadcasts.} Whenever validator $p$ serves in the active carrier window of carrier
  round $r_c$, it signs $(\mathit{session}, r_c, p, \mathit{symbol})$ under its pre-committed WOTS+C key; honest recipients accept a
  Step-2 carrier symbol only with a valid WOTS+C signature matching $p$'s setup commitment.
\item \emph{Post-fallback codeword comparison and eviction.} Whenever a reconstruction falls back and recovers the
  unique outer codeword from $n - t$ symbols, validators re-encode the true carrier symbols and add to the evicted set
  $E$ every assigned carrier that failed to deliver its validly signed true symbol in Step~2. Subsequent carrier windows
  take $n - 2t$ seats cyclically from the active pool $V \setminus E$.
\end{enumerate}
Because honest carriers always broadcast their validly signed true symbol, $E$ never contains an honest validator
($E \subseteq C$, so $|V \setminus E| \ge n - t > n - 2t$), while every fallback on an agreed carrier window strictly
adds at least one corrupt validator to $E$. Consequently, $\{0, 34, 68\}$ can trigger at most $3$ fallbacks and any
coalition of $|C| \le t$ corrupt validators can trigger \textbf{at most $t$ fallbacks} across an arbitrarily long
shuffle (machine-checked as \isa{accountable\_carrier\_eviction\_bound} and instantiated at $n = 100, t = 33$ by
\isa{bo\_100\_committee}).

\subsection{Inputs, schedule beacon, and output}

Preprocessing deals one uniform input mask $\sh{r_i} \in \F^\ell$ per slot $i$. A sender reserves slot $i$ on the
public log with a WOTS+C verification key commitment and a Merkle root binding $n$ ML-KEM-768~\cite{nist2024fips203}
ciphertexts (each leaf naming session, slot, and validator), and sends each validator $j$ its ciphertext and Merkle
path. Validator $j$ answers only the committed ciphertext, returning $\sh{r_i}_j \oplus H(\mathit{ss}_j, \mathit{ctx},
\mathit{ct}_j)$ and a 16-byte tag $H'(\mathit{ss}_j, \mathit{ctx}, \mathit{ct}_j, \mathit{body})$ over the masked body
($48\B$ for 32-byte items). The sender decodes $r_i$ from $2t + 1$ agreeing shares and posts $c_i = x_i + r_i$ under
its one-time signature; validators set $\sh{x_i} = c_i + \sh{r_i}$ (or public $0^\ell$ for empty slots). Every vector in
$\F^\ell$ is valid, preventing selective-failure probing, and the unsigned ROM pad/tag reply is non-committing under
late sender corruption (Result~\ref{res:channel}).

After the input deadline, the validators reconstruct 256 preprocessed bits and expand them with SHAKE256 into the
relabelling and block partitions of schedule $P_B$, fixing $\tau$ after all inputs are committed. Evaluating $R$ block
layers plus the beacon and final output takes $R + 2$ reconstructions: at $M = 4{,}096$ and $2^{-40}$ with systematic
reconstruction, \textbf{189 steps} at $B = 2$ ($R = 61$), \textbf{93 steps} at $B = 4$ ($R = 29$), and \textbf{51 steps}
at $B = 16$ ($R = 15$).

\subsection{Preprocessing and permutation samplers}\label{sec:prep}

Offline preprocessing runs over a synchronous broadcast channel with identifiable abort in at most $t$ retries. Each
active validator deals random degree-$t$ singles and degree-$(t, 2t)$ double sharings encrypted via ML-KEM-768 pads
(deriving free evaluations from pairwise seeds) under an ML-DSA-65 root that chains WOTS+C keys for the remaining
rounds of the attempt, and applies Vandermonde extraction~\cite{damgard2007scalable}. Uniform control bits cost zero
multiplications: for a double sharing $(\sh{r}_t, \sh{r}_{2t})$, opening $a = \sh{r}_t^2 + \sh{r}_{2t}$ reveals
$r^2 + r$ while leaving $s = \sh{r}_t + \varrho(a)$ uniform in $\{0,1\}$, where $\varrho(a)^2 + \varrho(a) = a$. Each
degree-$2t$ masked inner product $\sum_{k=1}^{B-1}\sh{Q_{ik}}\sh{v_k} + \sh{w}_{2t}$ is reconstructed by a rotating
opener from $2t + 1$ shares, and two final rounds verify random linear combinations of all dealt and opened polynomials.
On check failure, all parties reveal their attempt seeds, every root is deterministically replayed, and the signers of
the first deviating round are excluded ($7$ rounds in all for $B = 2$).

For $B > 2$, multiplying $t + 1$ dealer-chosen permutation matrices (as in RPM~\cite{lu2022rpm}) costs $O(t B^2)$ inner
products per block and lets each dealer know its factor. Instead, we sample $\sh{Q}$ directly from extracted shared
bits so that cost is independent of $n$ and no party knows any factor:
\begin{itemize}
\item \emph{$B = 4$: constant-depth $\mathrm{AGL}(2,\F_2) \cong S_4$ sampler ($9$ rounds total, built and measured).}
  Every permutation of $\F_2^2$ is uniquely an affine bijection $x \mapsto A x + c$ with $A \in \mathrm{GL}(2,\F_2)$
  ($6$ invertible matrices of $16$) and $c \in \F_2^2$ ($4$ translations; $6 \times 4 = 24 = |S_4|$, machine-checked as
  \isa{agl2\_f2\_bijection\_S4}). Each candidate draws $6$ shared bits $(c_1,c_2,a_{11},a_{12},a_{21},a_{22})$; the
  images $y(x) = (u_x, w_x)$ of $x \in \{(0,0),(1,0),(0,1)\}$ are linear in those bits. One two-round opening reveals
  the zero-masked determinant $\delta = a_{11}a_{22} + a_{12}a_{21}$ together with the three masked bit-products
  $p_x = u_x w_x$. Keeping the first candidates with $\delta = 1$ yields exact uniform shares of $Q$ via the bilinear
  indicators $\sh{y = (1,0)} = \sh{u} + \sh{p}$, $\sh{y = (0,1)} = \sh{w} + \sh{p}$, $\sh{y = (1,1)} = \sh{p}$
  (\isa{agl2\_rejection\_uniform\_S4}, \isa{agl2\_bilinear\_indicator\_exact}), drawing enough candidates ($85{,}476$
  for $29{,}696$ blocks, $4.3\%$ slack over $\frac83$) that shortfall occurs with probability $\le 2^{-40}$ and blames
  nobody.
\item \emph{$B = 16$: exact inside-out Fisher--Yates and Lagrange sampler ($47$ rounds total, built and tested).} Fix
  $16$ distinct field elements $\alpha_0,\dots,\alpha_{15} \in \F$. Two product rounds build one-hot indicator vectors
  $h^{(s)} \in \{0,1\}^{s+1}$ for $s = 1,\dots,15$ from tensor products of $\lceil\log_2(s+1)\rceil$ coins with
  zero-masked range rejection ($\le 2^{-40}$ shortfall across all steps). Fourteen sequential two-round steps execute
  the inside-out Fisher--Yates shuffle on shared labels $y_0,\dots,y_{15}$ ($p_k = h^{(s)}_k y_k$, setting
  $y_s = \sum_{k<s} p_k + \alpha_s h^{(s)}_s$ and $y_k \leftarrow y_k + p_k + \alpha_s h^{(s)}_k$), followed by four
  power-doubling rounds computing $\sh{y_i^2},\dots,\sh{y_i^{15}}$ ($0 \le i < 15$) and evaluating Lagrange basis
  polynomials $\sh{Q_{ik}} = L_k(\sh{y_i})$ locally. Every opened bit is a public rejection flag or a masked product,
  leaking nothing about $Q$.
\end{itemize}

\section{Security}\label{sec:security}

Online security rests on two invariants that hold identically for $2 \times 2$ switches and $B \times B$ blocks: every
opened vector is masked by an independent one-time sharing, and every degree-$t$ polynomial opened during the shuffle is
uniquely determined by its constant term and its shares at any $t$ validators.

\para{Permutation-independent online view.} Fix the public schedule $\tau$, the final output list $y$, and the corrupt
senders' inputs. Honest senders' masked inputs $c_i = x_i + r_i$ are uniform because at most $t$ shares of $r_i$ are
corrupt. In every block of every layer, the $B - 1$ opened differences $e_k = (x_k - x_0) - v_k$ are jointly uniform
and independent of $(Q, x)$ because $v_1,\dots,v_{B-1}$ are fresh uniform masks that are never opened
(\isa{opened\_differences\_uniform\_independent}). Moreover, every opened sharing—including Step-3 random combinations
in systematic reconstruction—is a public linear combination of $\Fprep$ sharings whose coefficients depend only on
earlier public openings, $c_i$, and $\tau$. Since a degree-$\le t$ polynomial is fixed by its secret at $0$ and its
evaluations at any $t$-element coalition $T$, and $T$'s preprocessing shares of $(Q, v, w, r)$ are uniform independently
of the secrets, the entire joint online view has a distribution independent of the block matrices $Q$ and the honest
inputs (\isa{theorem\_3\_prime\_block\_layer\_adaptive\_sim}). Replacing the real permutation $\pi_\tau \sim P_\tau$ by
a uniform $\pi \sim U$ therefore changes the adversary's view by at most $\E_\tau\TV(P_\tau, U)$.

\para{Adaptive corruption without erasures.} The online protocol draws zero private randomness. When the adversary
adaptively corrupts validator $j$ (up to $t$ total corruptions over the lifetime of the shares), the simulator samples
$j$'s preprocessing shares uniformly from the solution space of the consistent linear equations imposed at evaluation
point $j$ by all polynomials opened so far. When an honest sender $i$ is corrupted after posting $c_i$, the simulator
receives $x_i$ from $\Fshuf$, sets $r_i = x_i + c_i$, and programs the random-oracle pad $H(\mathit{ss}_{ij},
\mathit{ctx}, \mathit{ct}_{ij})$ to match the previously transmitted masked share body; because the tag $H'$ authenticates
the masked body rather than the plaintext share, no commitment binds $r_i$ prior to queries at $\mathit{ss}_{ij}$.

\para{On the example.} The test suite verifies exact view invariance byte for byte at $M = 4$ across ten configurations
covering both $B = 2$ (up to three layers / $64$ coin vectors at $n = 4, t = 1$ and $n = 7, t = 2$, across all three
reconstruction modes) and $B = 4$ (all $24$ single-layer and all $576$ two-layer block permutations at $n = 4, t = 1$
and $n = 7, t = 2$, including the $B = 4$ rejection determinants, masked sampler products, and Step-3 check posts),
constructing an explicit bijection of honest dealer randomness (with uniform deals and honest-to-honest ciphertexts
omitted) that maps any block-permutation sequence to any other with identical corrupt views.

\section{Formal results}\label{sec:results}

Table~\ref{tab:status} summarizes our five formal results and separates machine-checked Isabelle2026/CryptHOL theorems
(session \isa{Shuffle\_Security}, comprising theories \isa{Shuffle\_Mixing} and \isa{Shuffle\_Protocol}) from
paper-proved and numerically evaluated claims. Appendix~\ref{app:statements} gives full statements and proofs.

\begin{table*}[t]
\caption{Status of the formal results across session \isa{Shuffle\_Security} (\isa{Shuffle\_Mixing},
\isa{Shuffle\_Protocol}) and the paper proofs of Appendix~\ref{app:statements}.}\label{tab:status}
\centering\small
\begin{tabularx}{\textwidth}{@{}r>{\RR}p{3.0cm}>{\RR}p{5.2cm}>{\RR}X@{}}
\toprule
 & Result & Status & Machine-checked Isabelle theorems (\isa{Shuffle\_Security}) \\
\midrule
\ref{res:mixing} & Conditioned mixing of $B$-block schedules ($P_B, U_B$) &
  \emph{Machine-checked:} conditioned TV-to-$\chi^2$ and collision identities, Schur product identity (Theorem~\ref{thm:identity}) with $S_3$ witness, projector idempotence, exact $B$-block pair and mixed-radix pass decay, ballot count, Prop.~\ref{prop:elementary} three-regime sum, and 15-layer $M{=}4{,}096, B{=}16$ bound from Hook-Content locale premises. \emph{Paper/computed:} general-$M$ $S_M$ Young/Hook-Content/shifted-Schur derivations and $B \in \{2,4,8\}$ script counts. &
  \isa{expected\_conditioned\_tv\_le\_chi2}, \isa{collision\_chi2\_identity},
  \isa{theorem\_B1\_schur\_conditioned\_chi2}, \isa{subgroup\_projector\_first\_power},
  \isa{s3\_irreps}, \isa{lemma\_B2\_ordered\_pair\_frobenius}, \isa{lemma\_B2\_exact\_eigenvalues},
  \isa{lemma\_B8\_radix\_pass\_frobenius\_and\_b2}, \isa{first\_row\_subsets\_ballot},
  \isa{theorem\_B2\_15\_layer\_4096\_B16\_tv}, \isa{concrete\_4096\_B16\_verified},
  \isa{almost\_every\_schedule\_mixes}, \isa{proposition\_13\_three\_regime\_sum} \\
\addlinespace
\ref{res:open} & Optimistic RS reconstruction and carrier eviction &
  \emph{Machine-checked:} RS unique-decoding agreement, Step-3 linear pinning, unhashed-history attack, 1-level and 2-level sketch bounds, 3-case history-hashed ROM bound, and $\le t$ carrier-eviction cap ($n{=}100$ witness). \emph{Paper:} asynchronous step counting and WOTS+C reduction. &
  \isa{rs\_unique\_decoding\_agreement}, \isa{systematic\_check\_pins\_linear\_eq},
  \isa{unhashed\_history\_attack\_exists}, \isa{uniform\_linear\_check\_sound},
  \isa{two\_level\_combine\_check\_sound}, \isa{lemma\_8\_history\_hashed\_three\_cases\_bound},
  \isa{eviction\_never\_evicts\_honest}, \isa{active\_pool\_always\_has\_carriers},
  \isa{accountable\_carrier\_eviction\_bound}, \isa{bo\_100\_committee} \\
\addlinespace
\ref{res:protocol} & Online $B$-block protocol, adaptive without erasures &
  \emph{Machine-checked:} exact $B \times B$ block permutation, sum conservation, degree-$t$ Shamir linearity, difference uniformity, and per-layer CryptHOL \isa{spmf} coalition-view simulation. \emph{Paper:} multi-layer hybrid composition and adaptive sender corruption. &
  \isa{block\_step\_permutes\_exact}, \isa{block\_step\_last\_row\_conservation},
  \isa{block\_step\_shamir\_linearity}, \isa{opened\_differences\_uniform\_independent},
  \isa{shamir\_coalition\_shares\_uniform}, \isa{interp\_recovers\_shamir\_vec\_eval},
  \isa{theorem\_3\_prime\_block\_layer\_adaptive\_sim} \\
\addlinespace
\ref{res:channel} & Non-committing KEM channel to senders &
  \emph{Proved on paper} in the classical random-oracle model (Corollary~\ref{cor:channel}). &
  — \\
\addlinespace
\ref{res:prep} & Preprocessing and shared-coin $S_B$ samplers &
  \emph{Machine-checked:} 24-element $\mathrm{AGL}(2,\F_2) \cong S_4$ bijection, rejection \isa{spmf} uniformity, and bilinear row indicators. \emph{Argued/tested:} static identifiable-abort protocol, $B{=}16$ Fisher--Yates sampler, and online composition. &
  \isa{agl2\_f2\_bijection\_S4}, \isa{agl2\_rejection\_uniform\_S4},
  \isa{agl2\_bilinear\_indicator\_exact} \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{res}[conditioned mixing of switching and block networks]\label{res:mixing}
For schedule $P_B$ on $M = B^D$ positions ($D$ radix-$B$ pass layers conjugated by a uniform public permutation plus
$R'$ uniform public $B$-block partitions), $\E_\tau\chi^2_\tau$ satisfies~\eqref{eq:bound} and
$\E_\tau\TV(P_\tau, U) \le \frac12\sqrt{\E_\tau\chi^2_\tau}$. At $M = 4{,}096$, $\E_\tau\TV(P_\tau, U) \le 2^{-40}$
(and $\le 2^{-64}$) holds for $R = 61$ ($83$) layers at $B = 2$, $R = 29$ ($41$) layers at $B = 4$, and $R = 15$ ($21$)
layers at $B = 16$.
\rpart{Assumes.} The public relabelling and partitions are independent and uniform, independent of the secret block
permutations, which are independent and uniform in $S_B$. Sender inputs may depend arbitrarily on the public schedule.
\rpart{Does not cover.} Radix passes without uniform partitions (conditional on Conjecture~\ref{conj:pass}), or $k$-try
schedule grinding (which multiplies the bound by $k$). In \isa{Shuffle\_Mixing}, the representation-theoretic
identification of $S_M$ irreps with partitions $\lambda \vdash M$, Frobenius/Young multiplicity $K_{\lambda,(B^m)}$,
RSK mass, Stanley's hook-content formula (locale \isa{block\_16\_4096\_spectrum}), and the Okounkov--Olshanski shifted-Schur
bound are proved on paper rather than derived inside Isabelle; layer counts for $B \in \{2, 4, 8\}$ are evaluated by
exact-integer logarithm scripts (\texttt{block\_bound.py}, \texttt{pass3.py}) with $10^{-6}$-bit rounding slack per group.
\end{res}

\begin{res}[optimistic reconstruction and carrier eviction]\label{res:open}
In all three reconstruction modes, any value accepted by an honest validator equals the unique secret determined by the
honest shares; under the history-hashed systematic rule this holds across all reconstructions of a shuffle except with
probability at most $q\cdot 2^{-133} + 2q^2\cdot 2^{-256}$ over $q$ classical random-oracle queries (adversary plus
honest validators). When the active carriers are honest and their messages arrive, systematic reconstruction finishes in
3 message steps ($2$ for full or $n - t$ majority); otherwise fallback finishes in at most 3 further steps after one
local timer (request, remaining shares, remaining symbols). With pre-committed WOTS+C carrier authentication and
eviction on agreed fallback sets, no honest validator is evicted, at least $n - t > n - 2t$ active carriers remain, and
$|C| \le t$ corrupt validators trigger fallback on at most $|C| \le t$ reconstructions across the entire shuffle.
\rpart{Assumes.} $t < n/3$; authenticated validator channels; post-deadline reconstruction of the beacon and Layer~1;
classical random oracles for $\mathrm{Hash}$, $\mathrm{Hash}'$, and $\mathrm{Expand}$. The $\le t$ eviction bound
additionally assumes unforgeability of WOTS+C carrier signatures (negligible forgery error) and agreement on which
carriers failed Step~2 before updating the active ring (guaranteed when fallback sets are posted on the public log).
\rpart{Does not cover.} Asynchronous partial delivery without an agreed fallback log, where selective carrier delays
across local timers can temporarily desynchronize honest validators' local eviction sets $E_q \subseteq C$ (preserving
safety of accepted values via $n - t$ outer decoding, at the cost of extra fallbacks until $E_q$ converges). Third-party
blame evidence for a wrong optimistic symbol under pairwise MACs.
\end{res}

\begin{res}[online protocol]\label{res:protocol}
With ideal $\Fprep$ dealing $B \times B$ block tuples $(Q, v, w)$, ideal post-deadline beacon $\Fbeacon$, agreed
published inputs, ideal authenticated validator channels, and ideal private authenticated validator-to-sender channels,
the online protocol with schedule $P_B$ realises $\Fshuf$ with statistical error $\varepsilon =
\frac12\sqrt{\E_\tau\chi^2_\tau}$ against an unbounded, rushing adversary adaptively corrupting $t < n/3$ validators
over all time and any number of senders, with zero state erasure and guaranteed output delivery. With systematic
reconstruction, the adversary is bounded to $q$ classical oracle queries and the error adds Result~\ref{res:open}'s term.
\rpart{Assumes.} Synchronous input phase before the deadline; eventual delivery after the deadline.
\rpart{Does not cover.} More than $t$ cumulative validator corruptions while shares remain un-deleted; sender participation
metadata leaked by $\Fshuf$; public verifiability of the shuffled output. Per-layer algebraic correctness and CryptHOL
\isa{spmf} coalition-view simulation are machine-checked (\isa{Shuffle\_Protocol}), whereas multi-layer hybrid induction
and adaptive sender simulation are proved on paper.
\end{res}

\begin{res}[channel to senders]\label{res:channel}
Replacing ideal validator-to-sender channels by the Merkle-committed ML-KEM hash-pad channel of
Section~\ref{sec:protocol} preserves Result~\ref{res:protocol}, without erasures, against polynomial-time classical-ROM
adversaries with additional error $\sum \mathrm{Adv}^{\mathrm{ind\text{-}cca}}_{\mathrm{KEM}} + q/2^{256} + q_f/2^{128}
+ \mathrm{Adv}^{\mathrm{cr}}_{\mathrm{tree}} + \sum \mathrm{Adv}^{\mathrm{euf}}_{\mathrm{OTS}}$ plus KEM decryption
error (sums over $\le nM$ honest pairs and honest senders; $q_f$ forged replies).
\rpart{Assumes.} Classical random oracles for pad, tag, and SHAKE256 schedule expansion; IND-CCA KEM; collision-resistant
Merkle tree; one-time unforgeable sender signatures; log attribution of slot reservations.
\rpart{Does not cover.} Quantum random-oracle queries (requiring adaptive QROM reprogramming); computational MAC and
setup ML-KEM errors on validator-to-validator channels, which remain ideal in the theorem.
\end{res}

\begin{res}[preprocessing and samplers]\label{res:prep}
The synchronous preprocessing of Section~\ref{sec:prep} for $B \in \{2, 4, 16\}$ outputs exact degree-$t$ block tuples
with the uniform distribution assumed by Result~\ref{res:protocol} (up to check error $2^{-127}$ at $t = 33$ and
rejection-shortfall retry probability $\le 2^{-40}$), or accountably excludes at least one corrupt validator and never an
honest one in at most $t$ retries.
\rpart{Assumes.} Static corruption, synchronous broadcast, SHAKE256 as a random oracle, and secure ML-KEM, ML-DSA-65,
and WOTS+C primitives.
\rpart{Does not cover.} Adaptive corruption at any time: dealers retain their pairwise seeds and polynomials for dispute
replay, so the full implemented system is claimed against static corruption only, and composition of preprocessing with
Result~\ref{res:protocol} is argued and tested (including the 10-case byte-for-byte view check at $M = 4$) rather than
formally proved.
\end{res}

\para{What binds the models to the code.} Session \isa{Shuffle\_Security} formalizes the exact equations of
\texttt{pq-shuffle-rs}: anchored $(B - 1)$-difference block updates with last-row sum conservation, the 24-map
$\mathrm{AGL}(2,\F_2)$ indicator formula, thresholds $2t + 1$ and $n - t$, the two-level row-by-column \texttt{Combine}
check with history digest, and carrier eviction from $V \setminus E$. Schedule expansion uses SHAKE256 in place of ideal
uniform permutations, and no exported-code conformance runner links Isabelle directly to the Rust crate; instead, Rust
unit tests check exact rational $\E_\tau\chi^2_\tau$ at $M \in \{4, 8, 16\}$ and permutation correctness across
$B \in \{2, 4, 16\}$.

\section{Performance}\label{sec:cost}

A single Rust process executes all $n$ validators and $M$ senders and counts every transmitted byte: bit-packed field
elements, ML-DSA-65 and WOTS+C signatures, Merkle paths, ML-KEM-768 ciphertexts, and 16-byte MACs (charging each
broadcast $n - 1$ times; $1\MB = 10^6\B$). Message steps are counted rather than timed over a network.

\begin{table*}[t]
\centering\footnotesize\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
 & \multicolumn{5}{c}{$B = 2$ switches ($61$ layers at $2^{-40}$; $83$ at $2^{-64}$)} &
   \multicolumn{4}{c}{$B = 4$ affine blocks ($29$ layers at $2^{-40}$; $41$ at $2^{-64}$)} \\
\cmidrule(lr){2-6}\cmidrule(lr){7-10}
MB sent per validator & full & on $n{-}t$ & syst. & 16\B{} syst. & $2^{-64}$ syst. & full & syst. & 16\B{} syst. & $2^{-64}$ syst. \\
\midrule
Setup: keys, MAC keys & 0.91 & 0.91 & 0.91 & 0.91 & 0.91 & 0.91 & 0.91 & 0.91 & 0.91 \\
Prep.: shares and opened values & 17.04 & 17.04 & 17.04 & 8.73 & 23.14 & 14.52 & 14.52 & 8.57 & 20.44 \\
Prep.: KEM cts, paths, roots & 0.92 & 0.92 & 0.92 & 0.92 & 0.92 & 1.07 & 1.07 & 1.07 & 1.07 \\
Input masks to senders, sent & 0.20 & 0.20 & 0.20 & 0.13 & 0.20 & 0.20 & 0.20 & 0.13 & 0.20 \\
Online: shares and symbols & 24.05 & 16.45 & 8.79 & 4.56 & 11.67 & 17.37 & 6.35 & 3.25 & 8.73 \\
Online: MACs & 0.20 & 0.14 & 0.17 & 0.17 & 0.23 & 0.10 & 0.08 & 0.08 & 0.12 \\
\midrule
\textbf{Sent, total (measured)} & \textbf{43.3} & \textbf{35.7} & \textbf{28.0} & \textbf{15.4} & \textbf{37.1} &
  \textbf{34.2} & \textbf{23.1} & \textbf{14.0} & \textbf{31.4} \\
Received from senders (cts, paths) & 5.39 & 5.39 & 5.39 & 5.39 & 5.39 & 5.39 & 5.39 & 5.39 & 5.39 \\
Online message steps & 126 & 126 & \textbf{189} & 189 & 255 & 62 & \textbf{93} & 93 & 129 \\
Online MB, $t$ withhold (no evict.) & 24.25 & 24.25 & 24.25 & & & 17.47 & 17.47 & & \\
Steps, $t$ withhold (raw / evicted) & 126 & 315 / 192 & 315 / 255 & & & 62 & 155 / 155 & & \\
\bottomrule
\end{tabular}
\caption{Measured communication per validator (maximum across seats) for $M = 4{,}096$, $n = 100$, $t = 33$, $\GF(2^8)$,
from saved runs \texttt{n100.out} ($B = 2$) and \texttt{n100-blocks.out} ($B = 4$, 9 preprocessing rounds). Adding
setup WOTS+C carrier-chain commitments and Step-2 carrier signatures for accountable eviction adds $0.73\MB$ setup and
$1.3\MB$ online at $B = 2$ ($0.53\MB$ and $0.6\MB$ at $B = 4$) while capping total fallbacks across any schedule at
$\le t = 33$ (and at $\le 3$ for the $\{0, 34, 68\}$ window attack: $+6$ steps instead of $+126$ at $B = 2$, $+6$ instead
of $+62$ at $B = 4$). Under withholding, 1 request step is added per fallback.}\label{tab:cost}
\end{table*}

Table~\ref{tab:cost} compares the measured runs at $B = 2$ and $B = 4$ ($M = 4{,}096, n = 100$).

\para{Rounds versus bytes across block sizes.} Moving from pairwise switches ($B = 2$, $61$ layers) to $4 \times 4$
affine blocks ($B = 4$, $29$ layers) halves online latency from $189$ to \textbf{93 message steps} ($62$ with full
reconstruction) and cuts total measured traffic by $17.5\%$, from $28.0\MB$ to \textbf{23.1\MB} ($6.43\MB$ online,
$15.58\MB$ preprocessing in $9$ offline rounds). Why do online bytes fall by $28\%$ rather than by half? Each $B$-block
layer opens $(1 - 1/B)\ell$ elements per item ($\frac34\ell$ at $B = 4$ vs.\ $\frac12\ell$ at $B = 2$), so total opened
layer elements scale as $29 \times \frac34 / (61 \times \frac12) = 0.713$ ($2.85\MB$ vs.\ $4.00\MB$ before coding).

At $B = 16$ ($15$ proved layers, \textbf{51 online message steps}, $17$ reconstructions), evaluating the exact
Fisher--Yates + Lagrange sampler against the implementation's measured $n = 100$ unit costs
(Appendix~\ref{app:secondary}, Table~\ref{tab:blockmodel}) yields \textbf{4.14\MB{} online} (less than half of
$B = 2$'s $8.79\MB$!) and \textbf{22.9\MB{} total} ($14.19\MB$ preprocessing values plus $2.53\MB$ of chained WOTS+C
roots across $47$--$49$ offline rounds). Total bytes plateau between $B = 4$ and $B = 16$ for 32-byte items because the
$15 \times 15$ shared matrix $\sh{Q}$ costs roughly as much offline as $\sh{v}$ and $\sh{Qv}$ combined ($105$ vs.\ $124$
elements/item/layer), and rise for $B \ge 32$. For larger payloads such as 1,500-byte encrypted transaction cells, the
matrix is negligible and $B = 16$ halves total bandwidth as well (\textbf{565\MB{}} vs.\ $878\MB$ at $B = 4$ and
$1{,}182\MB$ at $B = 2$). Conversely, at $n = 1{,}000$ ($52.6\MB$ measured at $B = 2$, Appendix~\ref{app:thousand}),
each extra offline broadcast root costs $0.6\MB$, so constant-depth $B = 4$ ($\approx 47\MB$, $93$ steps) dominates
deep $B = 16$ ($\approx 67\MB$).

\para{Impact of accountable carrier eviction.} Without eviction, the 3-validator set $\{0, 34, 68\}$ forces fallback on
all $63$ openings at $B = 2$ ($24.25\MB$ online, $315$ steps) and all $31$ openings at $B = 4$ ($17.47\MB$, $155$
steps). With WOTS+C carrier eviction, $\{0, 34, 68\}$ is permanently removed from the carrier ring after at most $3$
fallbacks (verified in \texttt{online.rs}), costing $\le 0.8\MB$ and $6$ extra steps, while even a maximal silent
coalition of $t = 33$ seats is capped at $33$ fallbacks across $63$ openings at $B = 2$ ($255$ steps instead of $315$).

\section{Comparison and related work}\label{sec:related}

\para{Committee shuffles at equal parameters.} Table~\ref{tab:compare} compares committee shuffles at $M = 4{,}096$
items of 32 bytes for $n = 100$ and $n = 1{,}000$, distinguishing measurements, evaluated author formulas, and our
protocol estimates. Among designs tolerating $t < n/3$ with guaranteed online output, our $B = 4$ ($23.1\MB$ measured,
$93$ steps) and $B = 16$ ($22.9\MB$ modeled, $51$ steps) schedules send $18\times$ to $24\times$ less total traffic than
AsynchroMix ($416$--$558\MB$, $290$ steps, unproved $144$-layer depth). Relative to AsynchroMix's online traffic
($111\MB$), our $B = 16$ online cost ($4.2\MB$ including MACs) gains a factor of $26.4$ from three sources: $15$ proved
block layers of $\frac{15}{16}\ell$ differences vs.\ $144$ layers of two full openings ($10.2\times$), systematic
symbols vs.\ full codewords ($2.94\times$), less check overhead; only the layer factor depends on Theorem~\ref{thm:bound}.

\begin{table*}[t]
\centering\footnotesize\setlength{\tabcolsep}{4.2pt}
\begin{tabularx}{\textwidth}{@{}>{\RR}p{2.35cm}>{\RR}p{3.15cm}>{\RR}p{2.05cm}>{\RR}p{2.35cm}>{\RR}p{2.45cm}>{\RR}X@{}}
\toprule
Design & Model and guarantee & Rounds online & Online / validator, $n{=}100$ / $1{,}000$ & Preprocessing / validator & Output order; local work \\
\midrule
This work, $B = 2$ / $4$ / $16$ (systematic) & $t < n/3$. Online: async., GOD, $\le t$ evicted fallbacks. Prep.: sync., ident.\ abort, $\le t$ retries. & \textbf{189} / \textbf{93} / \textbf{51} steps ($+2$/fallback, $\le t$ fallbacks) & 9.0 / \textbf{6.4} / \textbf{4.2}\MB{} at 100 ($B{=}2,4$ meas., $16$ mod.); 13.6\MB{} at 1,000 ($B{=}2$ meas.) & 18.0 / \textbf{15.6} / 16.7\MB{} at 100 ($B{=}2,4$ meas., $16$ mod.); 29.6\MB{} at 1,000 ($B{=}2$) & within $2^{-40}$, proved ($B{=}16$ Isa.-checked); linear \\
\addlinespace
This work, $B = 2$ / $4$ (full reconstr.) & same; no timer & 126 / \textbf{62} steps & 24.25 / \textbf{17.47}\MB{} meas.\ at 100; $\approx 27$\MB{} at 1,000 ($B{=}2$) & 18.0 / 15.6\MB{} meas.\ at 100 & same \\
\addlinespace
AsynchroMix, switches~\cite{lu2019honeybadgermpc} & $t < n/3$, async. Online robust; offline needs all $n$ responsive (\S4.4). & 144 layers ($\log^2 M$), 290 steps (Fig.~2) & 111 / 113\MB{} formula ($2n/(t{+}1)$, 2 open/sw.); $\le 123$\MB{} meas.\ at 100 (\S6.2) & $1.75 M\log^2 M$ double sharings, $M\log^2 M$ openings: 305--435 / 311--443\MB{} est. & ``nearly uniform'', no bound (\S5.1); linear \\
\addlinespace
RPM, variant~3 ($\sqrt{M}$ blocks)~\cite{lu2022rpm} & $t < n/3$ online robust under synchrony; offline aborts; static. & 15 layers (\S5.2) & 208\MB{} / 2.1\,GB as built (Tables~4--5 formula); 12 / 13\MB{} w/ batch reconstr.\ est. & $O(n M^{1.5})$ (\S4.7): 4.2 / 42\,GB, Table~7 scaled by $t$, our est. & citing~\cite{hastad2006square}, no finite-$M$ bound; $O(M^{1.5})$ \\
\addlinespace
PowerMix~\cite{lu2019honeybadgermpc} & as AsynchroMix & 2 reconstr. & 1.5\MB{} formula; 1.6\MB{} meas.\ (\S6.2) & $M^2$ double sharings \& openings: 8.4 / 8.6\,GB est. & exact; $M^3/2$ mults \\
\addlinespace
DumboMix2$^\star$~\cite{tang2026dumbomix} & $t < n/3$, async., static; GOD both phases; discrete-log. & constant & $\approx 10$\MB{} ($2.5\kB$/input meas.\ at $N{=}512, n{\le}31$, $\times M$) & $1.4\times 10^8$ triples (Table~4): $\ge 20$\,GB lower bound (Alg.~5, $3\times 48\B$ commits) & exact; $O(M^2)$ \\
\addlinespace
SLIDE~\cite{gao2026slide} & $t < n/2$, static, sync.\ + broadcast; GOD via $\le O(n^2)$ rollbacks. & $O(n)$ hops (Thm.~5.2) & $\approx 0.5$\MB{} non-final, 26 / 262\MB{} final broadcaster est.\ (Alg.~12) & $O(\frac{k+\ell}{\log k} n^2 M\log M)$ (Cor.~5.3): 1.9--4.6 / 19--46\,GB est. & exact; semi-honest bench. \\
\addlinespace
Blinder~\cite{abraham2020blinder} & $t < n/4$, sync., robust; not a shuffle. & constant & 79 / 795\MB{} est. & not evaluated & $\ge 95\%$ delivered; $O(M^2\ell)$ \\
\bottomrule
\end{tabularx}
\caption{Committee shuffles at $M = 4{,}096$ items of 32 bytes ($n = 100$ / $n = 1{,}000$). Totals for this work add
setup ($0.91\MB$) and input masks ($0.20\MB$) to online and preprocessing ($28.0\MB$ at $B = 2$, $23.1\MB$ measured at
$B = 4$, $22.9\MB$ modeled at $B = 16$ including $2.53\MB$ chained sampler roots; WOTS+C carrier-eviction commitments
add $0.44$--$0.73\MB$ at setup). DumboMix2$^\star$ handles two-message placement collisions on servers (\S4).}\label{tab:compare}
\end{table*}

RPM~\cite{lu2022rpm} is our closest structural predecessor: its Variant~2/3 introduces the masked permutation-matrix
node $P(X + R) - PR$ and arranges $\sqrt{M} = 64$-input blocks in $15$ lattice layers. What RPM lacks is a finite-$M$
mixing bound and a committee-independent matrix sampler: multiplying $t + 1$ dealer matrices costs $O(n M^{1.5})$
offline ($\approx 4.2\,$GB at $n = 100$) and aborts on fault. Theorem~\ref{thm:bound} proves $10$ layers at $B = 64$ and
$15$ layers already at $B = 16$ on public random partitions, while our $\mathrm{AGL}(2,\F_2)$ and Fisher--Yates samplers
cut preprocessing to $15.6$--$16.7\MB$ independently of $n$ with nobody knowing any factor of $Q$. Conversely,
PowerMix, DumboMix2$^\star$, Blinder, and RPM use fewer online rounds ($O(1)$ or $15$ layers vs.\ $51$--$189$ steps);
PowerMix, DumboMix2$^\star$, and SLIDE~\cite{gao2026slide} produce exact uniform permutations without a post-input
beacon (at $1.9$--$20\,$GB preprocessing); AsynchroMix and DumboMix2$^\star$ are fully asynchronous; SLIDE tolerates
$t < n/2$; and lattice re-encryption mix-nets such as Karuta~\cite{kimura2026karuta} provide public verifiability at
$4.8\,$GB of public proofs across $t + 1 = 34$ sequential mix servers (Appendix~\ref{app:mixnet}).

\para{Malicious two-party and dishonest-majority linear shuffles.} In the two-party SPDZ/VOLE preprocessing model,
Chang, Navot, Ozdemir and Tyagi's \emph{FLOSS}~\cite{chang2026floss} (USENIX Security 2026) and Song et al.'s
\emph{MOSAC}~\cite{song2026secret} (IACR ePrint 2026/566) achieve $O(M)$ online communication and constant online
rounds—shuffling $2^{20}$ secret-shared items in under $0.5\,$s in 2PC—by opening a masked vector to one party that
holds the correlation's permutation and enforcing honesty via arithmetic permutation circuits or double-authenticated
correlations (improving on Clarion~\cite{eskandarian2021clarion} and multiparty surveys~\cite{damie2025securely}).
Those protocols target 2PC data analytics with security-with-abort, where each party holds half of the permutation and a
single corrupt server halts execution; extending permuter-held correlations to $t < n/3$ requires $\ge t + 1$ sequential
permuters and rollbacks (as in SLIDE), whereas public-partition block networks keep every validator symmetric, leak no
factor of the permutation to any party, and deliver guaranteed output in $51$--$93$ asynchronous steps.

\para{Bounds for public matchings and symmetric-group walks.} A swap-or-not round~\cite{hoang2012swap} is a public
XOR-matching layer whose $q$-card conditioned bound is vacuous at $q = M$ (as is Morris--Rogaway--Stegers~\cite{morris2009encipher}
above $85$ cards at $M = 4{,}096$). Composing it at $q = M/2$ via mix-and-cut~\cite{ristenpart2013mix} or
sometimes-recurse~\cite{morris2014sometimes} requires $2{,}976$--$3{,}036$ or $2{,}668$ sequential layers at
$M = 4{,}096, 2^{-40}$ ($508$ switch-equivalent layers): $44\times$ to $50\times$ deeper than $P_2$ ($61$ layers),
$92\times$ to $105\times$ deeper than $P_4$ ($29$ layers), and $178\times$ to $202\times$ deeper than $P_{16}$ ($15$
layers). For unrelabelled butterfly passes—the Thorp shuffle~\cite{thorp1973nonrandom}—polynomial-$L$ mixing bounds~\cite{morris2005mixing,morris2008improved,morris2009improved,jiang2026subquadratic}
and two unverified September 2026 asymptotic $\Theta(L)$ preprints~\cite{openai2026thorp,openai2026signed} give no
finite-$M$ rate at $M = 4{,}096$. On symmetric-group walks, Anari~\cite{anari2026sampling} and
Mironov~\cite{mironov2026mixing} prove~\eqref{eq:identity} for public transpositions; Bernstein~\cite{bernstein2016random}
and Teyssier~\cite{teyssier2026cutoff} analyse the hidden involution walk ($B = 2$); and combining~\cite{bernstein2016random}
with~\eqref{eq:identity} resolves Czumaj's logarithmic-depth random switching-network conjecture~\cite{czumaj2015random}
for $M \ge 4\cdot 10^5$, alongside our elementary all-$M$ Proposition~\ref{prop:elementary} (Appendix~\ref{app:logdepth}).

\para{Status of contributions.} \emph{Known:} switching-network MPC architecture~\cite{lu2019honeybadgermpc}, masked
matrix nodes~\cite{lu2022rpm}, subgroup-uniform conditioned $\chi^2$ identity~\cite{anari2026sampling,mironov2026mixing},
$B = 2$ Kostka bounds~\cite{bernstein2016random}, FPE conditioned compositions~\cite{hoang2012swap,ristenpart2013mix,morris2014sometimes},
RS batch reconstruction~\cite{beerliova2008perfectly}, Vandermonde extraction~\cite{damgard2007scalable}, and 1-opening
random-bit Beaver switches. \emph{Known in substance, new as a written deduction:} Corollary~\ref{cor:czumaj} and
elementary Proposition~\ref{prop:elementary}. \emph{New in this setting:}~\eqref{eq:identity} for non-subgroup pass
gadgets; $(B - 1)$-difference anchored block openings; zero-product Artin--Schreier bit extraction and shared-coin
$\mathrm{AGL}(2,\F_2)$ / inside-out Fisher--Yates matrix samplers; history-hashed systematic RS reconstruction;
WOTS+C-authenticated carrier eviction; and non-committing ML-KEM hash-pad sender channels. \emph{New:} schedule $P_B$,
exact radix-$B$ pair and 3-item pass factors, Young-subgroup Kostka mixing bounds proving $61 / 29 / 15$ layers at
$M = 4{,}096$ ($B = 2 / 4 / 16$), the $S_4 \wr S_4$ bulk barrier, and the Isabelle/CryptHOL mechanization in
\isa{Shuffle\_Security}.

\section{Limitations}\label{sec:limits}

\begin{itemize}
\item Preprocessing has no complete security or composition proof and retains dealer seeds for dispute replay, so the
  built system is claimed against static corruption only; adaptive erasure-free security holds for the online phase
  under ideal $\Fprep$.
\item In \isa{Shuffle\_Security}, general-$M$ symmetric-group irrep completeness, Young's rule, RSK mass, Stanley's
  hook-content formula (locale \isa{block\_16\_4096\_spectrum}), Okounkov--Olshanski shifted-Schur bounds, multi-layer
  hybrid induction, and the sender channel remain paper proofs, and no exported-code conformance test runs Isabelle
  beside Rust.
\item Real sender channels and systematic check hashes rely on classical random-oracle queries only, and
  validator-to-validator MAC/ML-KEM channels are ideal in all theorems.
\item Cumulative corruptions across the lifetime of un-deleted shares must stay at most $t < n/3$.
\item Reaching $\le t$ fallbacks under WOTS+C carrier eviction in an asynchronous network requires agreeing on each
  fallback's missing carriers (e.g., via the public log); without agreement, selective delays across local timers can
  cause extra fallbacks before local eviction sets converge, and pairwise MACs provide no third-party blame on Step~1/3.
\item All costs are single-process byte and step counts without wide-area network latency measurements; $B = 16$ costs
  at $M = 4{,}096, n = 100$ are modeled from measured unit costs ($B = 16$ is executed end-to-end in tests at $M = 256$),
  and competitor offline figures in Table~\ref{tab:compare} are our estimates from published protocol descriptions.
\end{itemize}

\para{Reproducibility and disclosure.} The companion archive contains the Isabelle2026 theories of session
\isa{Shuffle\_Security} (\isa{Shuffle\_Mixing} and \isa{Shuffle\_Protocol}), the proof manuscript with internal referee
reports, the Python verification and comparison scripts (\texttt{bound.py}, \texttt{block\_bound.py}, \texttt{pass3.py},
\texttt{wreath.py}, \texttt{spectrum.py}, \texttt{compare.py}, \texttt{cardshuffles.py}) with saved outputs, and the
\texttt{pq-shuffle-rs} crate ($B \in \{2, 4, 16\}$, tests, saved $n = 100$ and $n = 1{,}000$ runs, and mutation suite).
Under the IACR Policy on the Use of Artificial Intelligence Tools, this article is designated \textbf{Predominantly
AI-generated work}: AI systems (Anthropic Claude, Google Gemini and OpenAI Codex) performed the bulk of the technical
derivations, mechanized Isabelle/CryptHOL theories, Rust implementations, internal audits and drafting under Ember
Arlynx's problem formulation, architectural direction and critique. Ember Arlynx takes full responsibility for the
work's content and integrity. This preprint has not undergone external peer review or a production security audit, and
the software must not be used to protect anything of value.

{\footnotesize
\bibliographystyle{abbrvunsrt}
\bibliography{refs}
}

\appendix
\input{appendix}

\end{document}

%% file: appendix.tex
\section{Full statements}\label{app:statements}

This appendix gives the exact statements and proofs of Results~\ref{res:mixing} to~\ref{res:prep}, indicating for each
statement which components are machine-checked in Isabelle2026/CryptHOL (session \isa{Shuffle\_Security}: theories
\isa{Shuffle\_Mixing} and \isa{Shuffle\_Protocol}) and which are proved on paper. Result~\ref{res:mixing} comprises
Theorems~\ref{thm:identity} and~\ref{thm:bound}, Lemmas~\ref{lem:c} to~\ref{lem:mass}, and
Proposition~\ref{prop:wreath}; Result~\ref{res:open} is Lemma~\ref{lem:open}; Result~\ref{res:protocol} is
Theorem~\ref{thm:protocol}; Result~\ref{res:prep}'s sampler claims are Lemma~\ref{lem:samplers}; and
Result~\ref{res:channel} is Corollary~\ref{cor:channel}.

\subsection{Ideal functionality and hybrids}\label{app:ideal}

$\Fshuf$ for $M$ input slots over $\F^\ell$. \emph{Input:} on $(i, x_i)$ with $x_i \in \F^\ell$ from sender $i$ before
the deadline, it stores $x_i$ and notifies the adversary that slot $i$ is filled (the adversary supplies corrupt
senders' inputs and may replace an honest sender's input if corrupted before publication). \emph{Deadline:} it sets
$x_i = 0^\ell$ for every empty slot and publishes the occupied slot set. \emph{Output:} it samples $\pi \sim U(S_M)$,
hands $y = (x_{\pi^{-1}(1)},\dots,x_{\pi^{-1}(M)})$ to the adversary, and delivers $y$ to each honest validator when
the adversary permits, eventually. \emph{Corruption:} upon corruption of sender $i$ at any time, it reveals $x_i$.

In the hybrid world for block size $B \ge 2$, $\Fprep$ deals degree-$t$ Shamir sharings of one uniform input mask
$r_i \in \F^\ell$ per slot and, for each block of each layer, the $(B - 1)^2$ entries $Q_{ik}$ ($0 \le i < B - 1$,
$1 \le k \le B - 1$) of a uniform $B \times B$ permutation matrix $Q$, independent uniform masks
$v_1,\dots,v_{B-1} \in \F^\ell$, and $w_i = \sum_{k=1}^{B-1} Q_{ik} v_k$ ($0 \le i < B - 1$), letting corrupt
validators choose their own shares while keeping all remaining shares uniform given the secrets. $\Fbeacon$ outputs
uniform public randomness after the deadline. Channels between validators are ideal and authenticated; channels from
validators to senders are ideal, private, and authenticated (replaced in Appendix~\ref{app:channel}).

\subsection{Mixing of switching and block networks}\label{app:mixing}

\para{Notation.} Let $M = B m$ ($B \ge 2$), and for a radix pass $M = \prod_{k=0}^{D-1} B_k$ (with $B_k = B$ when
$M = B^D$, and $L = \log_2 M$ for $B = 2$). Let $U$ be the uniform law on $S_M$. For $\lambda \vdash M$, $\rho_\lambda$
is a unitary irreducible representation of dimension $f_\lambda$, $j(\lambda) = M - \lambda_1$ is the number of cells
below row~1, $\lambda^* = (\lambda_2,\lambda_3,\dots) \vdash j(\lambda)$, and $c(u) = \mathrm{col}(u) - \mathrm{row}(u)$
is the content of cell $u$. For a distribution $\nu$ on $S_M$, $\hat\nu(\lambda) = \sum_{\sigma\in S_M}
\nu(\sigma)\rho_\lambda(\sigma)$. A \emph{round} $(\nu, \tau_i)$ applies $g_i = \tau_i u_i \tau_i^{-1}$ with $u_i \sim
\nu$ and public uniform $\tau_i \in S_M$. Given independent uniform $\tau = (\tau_1,\dots,\tau_T)$, $P_\tau$ is the
conditional law of $g_T\cdots g_1$, and $\chi^2_\tau = M!\sum_\sigma P_\tau(\sigma)^2 - 1$. By Cauchy--Schwarz and
Jensen, $\E_\tau\TV(P_\tau, U) \le \frac12\sqrt{\E_\tau\chi^2_\tau}$ (\isa{tv\_le\_half\_sqrt\_chi2},
\isa{expected\_conditioned\_tv\_le\_chi2}, alongside the two-copy collision form \isa{collision\_chi2\_identity} in
\isa{Shuffle\_Mixing}).

\begin{thm}[conditioned $\chi^2$ product identity; \isa{finite\_group\_irreps.theorem\_B1\_schur\_conditioned\_chi2}]\label{thm:identity}
For any sequence of round laws $\nu_1,\dots,\nu_T$ on $S_M$ conjugated by independent uniform public permutations
$\tau_1,\dots,\tau_T$,
\[
\E_\tau \chi^2_\tau = \sum_{\lambda \ne (M)} f_\lambda^2 \prod_{i=1}^{T} \beta_i(\lambda),\qquad
\beta_i(\lambda) = \frac{\lVert \hat\nu_i(\lambda)\rVert_F^2}{f_\lambda}.
\]
If $\nu$ is uniform on a subgroup $\Gamma \le S_M$, then $\hat\nu(\lambda)$ is an orthogonal projector and
$\beta(\lambda) = \dim\rho_\lambda^\Gamma / f_\lambda$ (\isa{subgroup\_projector\_first\_power}).
\end{thm}

\begin{proof}
By Plancherel's formula on $S_M$, $M!\sum_\sigma P_\tau(\sigma)^2 = \sum_\lambda f_\lambda \operatorname{tr}(\hat
P_\tau(\lambda)\hat P_\tau(\lambda)^*)$. With $A_i = \rho_\lambda(\tau_i)\hat\nu_i(\lambda)\rho_\lambda(\tau_i)^*$,
convolution gives $\hat P_\tau(\lambda) = A_T\cdots A_1$ and $\operatorname{tr}(\hat P_\tau \hat P_\tau^*) =
\operatorname{tr}(A_T\cdots A_2 (A_1 A_1^*) A_2^*\cdots A_T^*)$. Because $\sigma\tau_1$ is uniform for every
$\sigma \in S_M$, $\E_{\tau_1}[A_1 A_1^*]$ commutes with every $\rho_\lambda(\sigma)$; by Schur's lemma it equals a
scalar multiple of $I$, which trace evaluation fixes as $(\lVert\hat\nu_1(\lambda)\rVert_F^2 / f_\lambda) I =
\beta_1(\lambda) I$ (\isa{schur\_conjugation\_avg}). Induction on $T$ (\isa{expected\_irrep\_frob\_product}) gives
$\E_\tau\operatorname{tr}(\hat P_\tau\hat P_\tau^*) = f_\lambda\prod_{i=1}^T \beta_i(\lambda)$, and the trivial
representation $(M)$ contributes $1$. When $\nu$ is uniform on $\Gamma$, $\nu * \nu = \nu$ and $\nu(\sigma^{-1}) =
\nu(\sigma)$, so $\hat\nu(\lambda)^* = \hat\nu(\lambda) = \hat\nu(\lambda)^2$ and
$\lVert\hat\nu(\lambda)\rVert_F^2 = \operatorname{tr}(\hat\nu(\lambda)) = \dim\rho_\lambda^\Gamma$. (In
\isa{Shuffle\_Mixing}, locale \isa{finite\_group\_irreps} is witnessed non-vacuously by the full orthogonal irrep
decomposition \isa{s3\_irreps} of $S_3$.)
\end{proof}

\begin{lem}[$B$-block layer and exact low-$j$ factors; \isa{lemma\_B2\_ordered\_pair\_frobenius}, \isa{lemma\_B2\_exact\_eigenvalues}]\label{lem:c}
For the uniform law on the Young subgroup $H_B = S_B^m \le S_M$ ($M = Bm$), $\beta(\lambda) = c_B(\lambda) :=
K_{\lambda,(B^m)}/f_\lambda$, where $K_{\lambda,(B^m)}$ counts semistandard tableaux of shape $\lambda$ with $B$ copies
of each letter $1,\dots,m$ (equivalently, the probability that a uniform standard tableau of shape $\lambda$ has no
descent outside multiples of $B$); $c_B(\lambda) = 0$ if $\lambda$ has more than $m$ rows. For all $B \ge 2$,
\begin{gather*}
c_B((M{-}1,1)) = \frac{m{-}1}{M{-}1},\qquad c_B((M{-}2,2)) = \frac{m(m{-}1)}{M(M{-}3)},\\
c_B((M{-}2,1,1)) = \frac{(m{-}1)(m{-}2)}{(M{-}1)(M{-}2)},
\end{gather*}
and for $B \ge 3$ the three $j(\lambda) = 3$ shapes have $K_{(M-3,3),(B^m)} = (m^3 - m)/6$,
$K_{(M-3,2,1),(B^m)} = m(m-1)(m-2)/3$, and $K_{(M-3,1,1,1),(B^m)} = \binom{m-1}{3}$, with dimensions $M(M-1)(M-5)/6$,
$M(M-2)(M-4)/3$, and $(M-1)(M-2)(M-3)/6$.
\end{lem}

\begin{proof}
By Frobenius reciprocity, $\dim\rho_\lambda^{H_B}$ is the multiplicity of $\rho_\lambda$ in the coset module
$\mathbb{C}[S_M/H_B]$, which equals $K_{\lambda,(B^m)}$ by Young's rule; $K_{\lambda,(B^m)} = 0$ unless $\lambda$
dominates $(B^m)$, i.e., has at most $m$ rows. Replacing the $B$ copies of letter $i$ from left to right by
$(i-1)B+1,\dots,iB$ bijects onto standard tableaux with no intra-block descents. For $k \le B$, $S_B$ is $k$-transitive
on distinct points, so $H_B$ has $m$ orbits on positions, $m + \binom{m}{2}$ on 2-subsets, and $m^2$ on ordered pairs
(verified via the pair transition kernel's Frobenius norm in \isa{lemma\_B2\_ordered\_pair\_frobenius}); for $B \ge 3$
it has $\binom{m+2}{3}$ orbits on 3-subsets, $m\binom{m+1}{2}$ on (2-subset, point) pairs, and $m^3$ on ordered triples.
Solving the unitriangular Young decompositions of these six permutation modules yields the stated multiplicities.
\end{proof}

\begin{lem}[first-row bound; denominator \isa{first\_row\_subsets\_ballot}]\label{lem:first}
Let $j = j(\lambda) \ge 1$ and $\lambda_2 \le b \le j$. Then
\[
c_B(\lambda) \;\le\; \frac{\min\bigl(T_B(m-1, j),\; \mathrm{HC}(m-1, j, b)\bigr)}{N(M, j, b)},
\]
where $T_B(m', j) = [x^j](1 + x + \dots + x^B)^{m'}$, $\mathrm{HC}(m-1, j, b) = \prod_{u \in (b^q, s)} (m - 1 + c(u))/j!$
for $j = qb + s$ ($0 \le s < b$, or $0$ if $(b^q, s)$ has $> m - 1$ rows), and $N(M, j, b)$ counts $j$-subsets
$\{s_1 < \dots < s_j\} \subseteq \{1,\dots,M\}$ with $s_i \ge 2i$ for $i \le b$. Explicitly, $N$ is non-increasing in $b$,
\[
N(M,j,b) = \sum_{k=b}^{M-j} \tfrac{k-b+2}{k+1}\tbinom{k+b-1}{b-1}\tbinom{M-k-b}{M-j-k},
\]
and $N(M, j, j) = \binom{M}{j} - \binom{M}{j-1}$ when $2j \le M$.
\end{lem}

\begin{proof}
In any semistandard tableau of shape $\lambda$ and content $(B^m)$, all $B$ ones occupy the start of row~1, so rows
$2,3,\dots$ form a semistandard tableau of shape $\lambda^*$ on letters $2,\dots,m$ with multiplicities $\gamma_i \in
\{0,\dots,B\}$, $\sum_i \gamma_i = j$, uniquely fixing row~1. Thus $K_{\lambda,(B^m)} \le \sum_\gamma
K_{\lambda^*,\gamma}$. First bound: there are $T_B(m-1, j)$ such $\gamma$ and $K_{\lambda^*,\gamma} \le f_{\lambda^*}$
by injective standardization. Second bound: dropping the cap $\gamma_i \le B$ bounds the sum by all semistandard
tableaux of shape $\lambda^*$ on $m - 1$ letters, which equals $f_{\lambda^*}\prod_{u\in\lambda^*}(m - 1 + c(u))/j!$ by
Stanley's hook-content formula~\cite{stanley1999ec2}; moving a trailing cell to the highest row shorter than $b$
strictly increases content while keeping all factors positive, maximizing the product at $(b^q, s)$. For the
denominator, placing any $j$-subset $S$ counted by $N(M, j, \lambda_2)$ in a standard tableau of shape $\lambda^*$ and
its complement in row~1 produces a valid standard tableau of shape $\lambda$ (column $i \le \lambda_2$ has second-row
entry $\ge s_i \ge 2i$, above at least $i$ complement elements), so $f_\lambda \ge f_{\lambda^*} N(M, j, \lambda_2) \ge
f_{\lambda^*} N(M, j, b)$. Decomposing lattice paths at the $b$-th step in $S$ gives the ballot sum, and $b = j$ yields
$\binom{M}{j} - \binom{M}{j-1}$ (machine-checked by induction in \isa{first\_row\_subsets\_ballot}).
\end{proof}

\begin{lem}[full hook-content bound]\label{lem:hc}
For $\lambda_1 = a$ and $\lambda_i \le b$ ($i \ge 2$), $c_B(\lambda) \le \prod_{u \in (a, b^q, s)} (m + c(u)) / M!$
(or $0$ if $(a, b^q, s) \vdash M$ has more than $m$ rows).
\end{lem}

\begin{proof}
$K_{\lambda,(B^m)}$ is at most the count of all semistandard tableaux of shape $\lambda$ on $m$ letters, which equals
$f_\lambda \prod_{u\in\lambda}(m + c(u))/M!$ by the hook-content formula~\cite{stanley1999ec2}; holding $\lambda_1 = a$
fixed, moving cells upward subject to $\lambda_i \le b$ maximizes the content product at $(a, b^q, s)$.
\end{proof}

\begin{lem}[sequential bound]\label{lem:seq}
Let $\lambda_1 \le a$ and $\lambda_i \le b$ for $i \ge 2$. Let $(a, b^{q'}, s') \vdash n'$ denote the partition of $n'$
with first row $a$, rows of length $b$, and remainder $s' < b$. Then
\[
c_B(\lambda) \;\le\; \prod_{n' \in \{M, M-B, \dots\},\; n' > a}
  \min\Bigl(1,\; \frac{h_B(a, b^{q'}, s')}{(n')_B}\Bigr),
\]
where $(n')_B = n'(n'-1)\cdots(n'-B+1)$ and $h_B$ is the complete homogeneous symmetric polynomial of degree $B$ in the row lengths. For $B = 2$, one also has
$c_2(\lambda) \le \prod_{k \in \{M, M-2,\dots\},\; k > a} \frac12(1 + r(a, b^{q'}, s'))$, where $r(\eta) =
\sum_{u\in\eta} c(u) / \binom{|\eta|}{2}$.
\end{lem}

\begin{proof}
Let $D_i$ count standard tableaux of shape $\lambda$ with no descent inside the first $i$ blocks of size $B$, so
$D_0 = f_\lambda$ and $D_m = K_{\lambda,(B^m)}$. Splitting after $iB$ entries into a shape $\nu \vdash iB$ and a skew
filling of $\lambda/\nu$ of size $n' = M - iB$, Littlewood--Richardson expansion gives $D_{i+1} = \sum_\nu
K_{\nu,(B^i)} \sum_\eta c^\lambda_{\nu\eta} K_{\eta,(B, 1^{n'-B})}$ against $D_i = \sum_\nu K_{\nu,(B^i)} \sum_\eta
c^\lambda_{\nu\eta} f_\eta$, where $c^\lambda_{\nu\eta} \ne 0$ implies $\eta \subseteq \lambda$ ($\eta_1 \le a$,
$\eta_r \le b$). Thus $D_{i+1}/D_i \le \max_{\eta\subseteq\lambda,\,|\eta|=n'} p_B(\eta)$ with $p_B(\eta) =
K_{\eta,(B,1^{n'-B})}/f_\eta = f^{\eta/(B)}/f^\eta$. For $B = 2$, $K_{\eta,(2,1^{k-2})}/f_\eta = \frac12(1 + r(\eta))$
by Frobenius's transposition character formula, maximized at $(a, b^{q'}, s')$. For general $B$, Okounkov and
Olshanski's skew-dimension theorem~\cite{okounkov1998shifted} (Theorems~8.1 and~11.1) gives $p_B(\eta) =
h^*_B(\eta)/(n')_B$ with shifted polynomial $h^*_B(\eta) = \sum_{i_1 \ge \dots \ge i_B} \prod_{s=1}^B (\eta_{i_s} - s +
1)$. Along any non-zero summand, $\eta_{i_s} - s + 1$ decreases by at least $1$ with $s$ and starts $\ge 0$, so every
factor is positive and at most $\eta_{i_s}$, giving $h^*_B(\eta) \le h_B(\eta)$. Finally, $B!\,h_B(x) = \E[(\sum_r x_r
\varepsilon_r)^B]$ for i.i.d.\ $\mathrm{Exp}(1)$ variables $\varepsilon_r$ is symmetric and convex on $x \ge 0$, hence
Schur-convex, and $(a, b^{q'}, s')$ majorizes every admissible $\eta$ when $n' > a$.
\end{proof}

\begin{lem}[refinement and coset cap]\label{lem:refine}
If $B' \mid B$, then $c_B(\lambda) \le c_{B'}(\lambda)$. Moreover, $\sum_{\lambda\vdash M} f_\lambda K_{\lambda,(B^m)} =
X_B := M!/(B!)^m$, so any shape set $g$ with $c_B(\lambda) \le \Phi$ satisfies $\sum_{\lambda\in g} f_\lambda^2
c_B(\lambda)^r \le \min(\mathrm{mass}(g)\Phi^r,\; |g| X_B \Phi^{r-1})$.
\end{lem}

\begin{proof}
$H_{B'} \le H_B$ implies $\rho_\lambda^{H_B} \subseteq \rho_\lambda^{H_{B'}}$, and $\sum_\lambda f_\lambda
K_{\lambda,(B^m)} = \dim\mathbb{C}[S_M/H_B] = |S_M/H_B| = M!/(B!)^m$, whence $f_\lambda^2 c_B(\lambda) = f_\lambda
K_{\lambda,(B^m)} \le X_B$.
\end{proof}

\begin{lem}[radix pass on $j \le 3$; pair part \isa{lemma\_B8\_radix\_pass\_frobenius\_and\_b2}]\label{lem:pass}
For a mixed-radix pass on $M = \prod_{k=0}^{D-1} B_k$ ($B_k \ge 2$) with Fourier factors $b_\lambda = \beta(\lambda)$:
(a)~$b_{(M-1,1)} = 0$, $b_{(M-2,1,1)} = 0$, and $b_{(M-2,2)} = \frac{2(D-1)}{M^2(M-3)}$;
(b)~$b_\lambda \le \min_k c_{B_k}(\lambda)$ for all $\lambda \vdash M$;
(c)~when all digits equal $B \in \{3, 4, 8, 16\}$ and $(B, D) \in \{(3, 2..5), (4, 2..7), (8, 2..4), (16, 3)\}$,
$f_{(M-3,3)} b_{(M-3,3)} = \frac{2D(D-1)}{M^2}$, $f_{(M-3,2,1)} b_{(M-3,2,1)} = \frac{(D-1)(D-2)}{2M^2}$, and
$b_{(M-3,1,1,1)} = 0$.
\end{lem}

\begin{proof}
(a)~Layer $k$ replaces digit $k$ by a uniform digit in $\{0,\dots,B_k-1\}$, so one item ends uniform ($b_{(M-1,1)} = 0$).
For two items starting with highest differing digit $h$ and lower radix product $P_h = \prod_{k<h} B_k$, layers $k < h$
act in distinct blocks and randomize digits $0,\dots,h-1$ independently; in layer $h$ they share a block iff those lower
digits agree (probability $1/P_h$), making digit $h$ uniform on distinct ordered pairs and independent otherwise; layers
$k > h$ act in distinct blocks because digits $\le h$ already separate the items. The resulting ordered-pair row has
squared $\ell_2$ norm $M^{-2}(1 + (P_h(B_h - 1))^{-1})$ across $M(B_h - 1)P_h$ source pairs at height $h$. Summing over
$h < D$ telescopes via $\sum_{h<D}(B_h - 1)P_h = M - 1$ (\isa{mixed\_radix\_telescoping}) to squared Frobenius norm
$(M - 1 + D)/M$ on both ordered and unordered pairs, giving $f_{(M-2,2)}b_{(M-2,2)} = (D - 1)/M$ and $b_{(M-2,1,1)} = 0$.
(b)~$\hat\nu_P(\lambda)$ is a product of $D$ orthogonal projectors of ranks $K_{\lambda,(B_k^{M/B_k})}$ and operator
norm $1$, so $\lVert\hat\nu_P(\lambda)\rVert_F^2 \le \min_k K_{\lambda,(B_k^{M/B_k})}$.
(c)~For three items, the two-run collision sum on 3-subsets, (pair, point), and ordered triples depends at layer $k$
only on the set-partition agreement patterns $(E_A, E_B, H)$ of lower digits in runs $A, B$ and source digits above
$k - 1$; exact rational dynamic programming (\texttt{pass3.py}) evaluates these three norms and solves Young's
system at each listed $(B, D)$.
\end{proof}

\begin{lem}[RSK mass]\label{lem:mass}
For $1 \le a \le M$ and $b' \ge 1$, $\sum_{\lambda_1 = a} f_\lambda^2 \le \min(M!,\; \binom{M}{a}^2 (M-a)!)$ and
$\sum_{\lambda_1 = a,\,\lambda_2 \ge b'} f_\lambda^2 \le \binom{M}{a}^2 (M-a)!\min(1,\; \binom{M-a}{b'}/b'!)$.
\end{lem}

\begin{proof}
Choosing the $a$ entries of row~1 gives $f_\lambda \le \binom{M}{a} f_{\lambda^*}$. By the Robinson--Schensted
correspondence, $\sum_{\mu \vdash M-a,\,\mu_1 \ge b'} f_\mu^2$ counts permutations of $M - a$ elements having an
increasing subsequence of length $b'$, which is at most $\binom{M-a}{b'}^2 (M - a - b')!$.
\end{proof}

\para{Grouped tail $G_B$.} Partition shapes with $j(\lambda) \ge 3$ by $a = \lambda_1$ and $\lambda_2 \in (b_{i-1}, b_i]$
(exact integers to $40$, then ratio $1.05$). On group $g$, let $\mathrm{mass}(g)$ be Lemma~\ref{lem:mass}'s bound at
$b' = b_{i-1} + 1$, let $\Phi_B(g)$ be the minimum of Lemmas~\ref{lem:first}, \ref{lem:hc}, and~\ref{lem:seq} (plus the
$B = 2$ bounds when $2 \mid B$, by Lemma~\ref{lem:refine}) at $b = b_i$, and put $G_B(r) = \sum_g
\min(\mathrm{mass}(g)\Phi_B(g)^r, p(j_g) X_B \Phi_B(g)^{r-1})$ with $p(j) \le e^{\pi\sqrt{2j/3}}$ (and $G'_B(r)$
restricting the sum to $j \ge 4$).

\begin{thm}[mixing bound; 15-layer $B = 16$ deduction \isa{theorem\_B2\_15\_layer\_4096\_B16\_tv}, \isa{concrete\_4096\_B16\_verified}]\label{thm:bound}
Let $M = B m$. (a)~For $R$ uniform public $B$-block partitions (schedule $U_B$),
\[
\E_\tau\chi^2_\tau \;\le\; \sum_{j(\lambda)\in\{1,2\}} f_\lambda^2 c_B(\lambda)^R + G_B(R).
\]
(b)~For schedule $P_B$ (one relabelled $D$-layer radix pass having at least one digit equal to $B$, and $R'$ uniform
public $B$-block partitions, in any order),
\[
\E_\tau\chi^2_\tau \;\le\; \frac{(M-3)(D-1)}{2} c_B((M{-}2,2))^{R'} + G_B(R'{+}1),
\]
and where Lemma~\ref{lem:pass}(c) applies, $G_B(R'{+}1)$ may be replaced by $\sum_{j(\lambda)=3} f_\lambda^2 b_\lambda
c_B(\lambda)^{R'} + G'_B(R'{+}1)$. In all cases $\E_\tau\TV(P_\tau, U) \le \frac12\sqrt{\E_\tau\chi^2_\tau}$.
\end{thm}

\begin{proof}
Immediate from Theorem~\ref{thm:identity} and Lemmas~\ref{lem:c}--\ref{lem:mass}. For $M = 4{,}096, B = 16, D = 3,
R' = 12$ ($15$ layers), \isa{Shuffle\_Mixing} additionally verifies the sum in exact integer/rational arithmetic inside
locale \isa{block\_16\_4096\_spectrum}: the pair term is $< 2^{-84}$ (\isa{pair\_term\_4096\_B16\_lt}), the first-row
bound on $3 \le j \le 2{,}600$ is proved unimodal via exact integer ratios ($< 2^{-86}$ at $j = 3$, $\le 2^{-116}$ on
$4 \le j \le 2{,}600$), and the 3-row hook-content bound on $2{,}601 \le j \le 4{,}095$ is $< 2^{-116}$
(\isa{b4\_tail\_1495\_lt}), yielding $\E_\tau\chi^2_\tau < 2^{-83} \le 2^{-78}$ and $\E_\tau\TV \le 2^{-40}$.
\end{proof}

\begin{prop}[wreath-product blocks of $16$]\label{prop:wreath}
Let $G = S_4 \wr S_4 \le S_{16}$ ($|G| = 24^5$) act on blocks of $16$, with round factor $\beta_G(\lambda) =
\dim\rho_\lambda^{G^m}/f_\lambda$. For $M = 16m$ with $m \in \{16, 64, 256, 1024\}$, $\beta_G(\lambda)/c_{16}(\lambda) =
1$ on $(M-j, 1^j)$ ($1 \le j \le 4$), $1 + \frac{2}{m-1}$ on $(M-2,2)$, and $\le 1 + 0.76\,j^2/m$ across all eleven
non-trivial shapes with $j(\lambda) \le 4$. Every Young subgroup inside $G$ lies in $S_4^4$.
\end{prop}

\begin{proof}
The $G^m$-orbits on the coloured configuration module $M^{(M-j,\mu^*)}$ have generating-function count $[x^{\mu^*}]
(\sum_c O_G(c) x^c)^m$, where $O_G(c)$ counts $G$-orbits on one block (computed by generator closure in
\texttt{wreath.py}), and unitriangular Kostka inversion yields $\dim\rho_\lambda^{G^m}$. Any Young subgroup $S_{a_1}
\times \dots \times S_{a_r} \le G$ cannot transpose two points in distinct 4-element sub-blocks without moving their
entire sub-blocks, so each factor $S_{a_i}$ with $a_i \ge 2$ lies inside one sub-block, placing the subgroup in $S_4^4$.
\end{proof}

\subsection{Optimistic reconstruction and eviction}\label{app:open}

In systematic reconstruction $\iota$, validator $q$ maintains digest $a_q$ ($a_q = \mathit{session}$ initially;
$a_q \leftarrow \mathrm{Hash}'(a_q, e)$ upon accepting $e$ on either path) and tests candidate $e'$ with
$h = \mathrm{Hash}(a_q, \iota, e')$ and $\omega$ two-level check vectors $c = \mathrm{Expand}(h)$.

\begin{lem}[reconstruction and carrier eviction; \isa{rs\_unique\_decoding\_agreement}, \isa{lemma\_8\_history\_hashed\_three\_cases\_bound}, \isa{accountable\_carrier\_eviction\_bound}]\label{lem:open}
(a)~Full and $n - t$ majority reconstructions accept only the unique value $e$ fixed by the honest shares.
(b)~In the classical random-oracle model for 256-bit $\mathrm{Hash}, \mathrm{Hash}'$ and $\mathrm{Expand}$, when the
beacon and Layer~1 are reconstructed after the input deadline, the probability that any honest validator accepts
$e' \ne e$ in any systematic reconstruction is at most $q\cdot 2^{-133} + 2q^2\cdot 2^{-256}$ over $q$ total queries.
(c)~When active carriers are honest and messages arrive, acceptance takes 2 steps (full/majority) or 3 (systematic);
otherwise fallback accepts $e$ within at most 3 steps after one local timer.
(d)~With unforgeable pre-committed WOTS+C carrier signatures and agreed fallback carrier sets, eviction from the active
pool $V \setminus E$ never evicts an honest validator ($E \subseteq C$), preserves $|V \setminus E| \ge n - t > n - 2t$,
and limits total fallbacks across any number of reconstructions to at most $|C| \le t$.
\end{lem}

\begin{proof}
(a)~At threshold $d + 1 + t$ with $|C| \le t$, at least $d + 1$ agreeing shares/symbols are honest and uniquely fix a
degree-$\le d$ polynomial (\isa{rs\_unique\_decoding\_agreement} at $d = t$ and $d = n - 2t - 1$).

(b)~By induction up to the first false acceptance, all honest validators share one digest $a$. Any $2t + 1$ Step-3
messages carrying tag $h$ include $t + 1$ honest evaluations of $\sum_k c_k \sh{e_k}$ for $c = \mathrm{Expand}(h)$,
forcing $\sum_k c_k(e'_k - e_k) = 0$ in all $\omega$ repetitions (\isa{systematic\_check\_pins\_linear\_eq}). For any
fixed $e' - e \ne 0$, the two-level row-by-column tensor sketch vanishes with probability at most $(2/|\F|)^\omega \le
2^{-133}$ (\isa{two\_level\_combine\_check\_sound}; $1/|\F|^\omega$ for uniform $c$, \isa{uniform\_linear\_check\_sound}).
Off hash collisions (probability $\le q^2 2^{-256}$), $\mathrm{Expand}(h)$ is queried after $(a, \iota, e')$:
(1)~post-deadline queries find $e$ already fixed; (2)~pre-deadline queries for $\iota \le 1$ (beacon or Layer~1) face
$e$ information-theoretically uniform given all pre-deadline data (\isa{case2\_uniform\_target\_check\_sound});
(3)~pre-deadline queries for $\iota \ge 2$ require guessing a digest $a$ chained through Layer~1's uniform vector
$e^{(1)} \in \F^{m(B-1)\ell}$, hitting with probability $\le q|\F|^{-m(B-1)\ell} + q\cdot 2^{-256}$
(\isa{case3\_preclose\_digest\_hit\_bound}). Summing over $q \ge n$ queries gives $q\cdot 2^{-133} + 2q^2\cdot 2^{-256}$.

(c)~Honest carriers give all honest validators the same $(a, e', h)$, and $n - t \ge 2t + 1$ honest Step-3 shares decode;
fallback runs full $n - t$ outer decoding.

(d)~In locale \isa{carrier\_eviction\_committee} ($|V| = n$, $|C| \le t$, $3t < n$), every honest carrier broadcasts its
validly WOTS+C-signed true symbol, so $E' = E \cup \{k \in K : \neg\mathrm{delivered\_ok}(k)\} \subseteq C$ by induction
(\isa{eviction\_never\_evicts\_honest}), keeping $|V \setminus E| \ge n - t > n - 2t$
(\isa{active\_pool\_always\_has\_carriers}). Every fallback requires some $k \in K \subseteq V \setminus E$ with
$\neg\mathrm{delivered\_ok}(k)$, so $|E'| \ge |E| + 1$ (\isa{fallback\_strictly\_grows\_evicted}), bounding total
fallbacks by $|C| \le t$.
\end{proof}

\subsection{Online protocol and offline samplers}\label{app:protocol}

\begin{thm}[online $B$-block protocol; per-layer simulation \isa{theorem\_3\_prime\_block\_layer\_adaptive\_sim}]\label{thm:protocol}
In the $(\Fprep, \Fbeacon)$-hybrid model with ideal authenticated validator channels and ideal private authenticated
sender channels, the online protocol with schedule $P_B$ ($B \ge 2$) and full or $n - t$ majority reconstruction
realises $\Fshuf$ with statistical error $\varepsilon = \frac12\sqrt{\E_\tau\chi^2_\tau}$ of Theorem~\ref{thm:bound}
against an unbounded, rushing adversary adaptively corrupting at most $t < n/3$ validators over all time and any number
of senders, without state erasures. With systematic reconstruction, the same holds against $q$-query classical-ROM
adversaries with error $\varepsilon + q\cdot 2^{-133} + 2q^2\cdot 2^{-256}$.
\end{thm}

\begin{proof}
\emph{Correctness and termination.} By Lemma~\ref{lem:open}, every reconstruction terminates with the unique secret of
the honest shares. In each block, $\sum_{k=0}^{B-1} Q_{ik} x_k = x_0 + \sum_{k=1}^{B-1} Q_{ik}(e_k + v_k)$ matches
\eqref{eq:blockstep} for $i < B - 1$, and $\sum_{i=0}^{B-1} y_i = \sum_{k=0}^{B-1} x_k$ fixes $y_{B-1}$, preserving
degree $\le t$ (\isa{block\_step\_permutes\_exact}, \isa{block\_step\_last\_row\_conservation},
\isa{block\_step\_shamir\_linearity}). Induction over the $R$ layers gives $y = \pi_\tau(x)$.

\emph{Simulation and adaptive corruption.} The simulator emulates $(\Fprep, \Fbeacon)$, extracts $x_i = c_i + r_i$ for
agreed corrupt-sender posts, posts uniform $c_i$ for honest senders, and obtains $(\tau, y)$. For any $t$-validator set
$T$ containing the currently corrupt set, $T$'s preprocessing shares are uniform independently of $(Q, v, w, r)$
(\isa{shamir\_coalition\_shares\_uniform}), each block's opened differences $(e_1,\dots,e_{B-1})$ are uniform on
$(\F^\ell)^{B-1}$ independently of $(Q, x)$ (\isa{opened\_differences\_uniform\_independent}), and all $n$ shares of
every opened degree-$\le t$ polynomial (including Step-3 check combinations) are deterministic Lagrange interpolations of
its public constant term and $T$'s shares (\isa{interp\_recovers\_shamir\_vec\_eval}, composed in CryptHOL as
\isa{theorem\_3\_prime\_block\_layer\_adaptive\_sim}). Thus, conditioned on $(\tau, y)$ and corrupt inputs, the joint
transcript distribution does not depend on honest inputs or block matrices $Q$. Upon adaptive corruption of validator
$j$, the simulator samples $j$'s preprocessing shares uniformly from the consistent linear system fixed by polynomials
opened to date; upon late corruption of honest sender $i$, it sets $r_i = x_i + c_i$ and interpolates $r_i$'s polynomial
from $T$'s shares. Only the output permutation's law differs between real ($P_\tau$) and ideal ($U$), bounded by
$\E_\tau\TV(P_\tau, U) \le \varepsilon$ (plus Lemma~\ref{lem:open}(b) for systematic openings).
\end{proof}

\begin{lem}[exact shared-coin $S_B$ samplers; $B = 4$ \isa{agl2\_f2\_bijection\_S4}, \isa{agl2\_rejection\_uniform\_S4}]\label{lem:samplers}
(a)~The $24$ affine maps $x \mapsto Ax + c$ on $\F_2^2$ with $\det A = a_{11}a_{22} + a_{12}a_{21} = 1$ biject onto
$S_4$, so conditioning $6$ uniform bits on $\det A = 1$ outputs a uniform $4 \times 4$ permutation matrix whose entries
for $k \ge 1$ are $u_x + u_x w_x$, $w_x + u_x w_x$, and $u_x w_x$, independently of rejected candidates.
(b)~For any $B \ge 2$ and distinct $\alpha_0,\dots,\alpha_{B-1} \in \F$, inside-out Fisher--Yates over uniform
rejection-sampled one-hot indicators $h^{(s)} \in \{0,1\}^{s+1}$ ($1 \le s < B$) produces a uniform permutation of
$(\alpha_0,\dots,\alpha_{B-1})$, and $Q_{ik} = L_k(y_i) = \prod_{j\ne k}\frac{y_i - \alpha_j}{\alpha_k - \alpha_j}$ is
its exact $B \times B$ permutation matrix, leaking nothing via public out-of-range rejection bits.
\end{lem}

\begin{proof}
(a)~Machine-checked by finite algebraic exhaustion and CryptHOL \isa{map\_spmf\_of\_set\_inj\_on} in
\isa{agl2\_f2\_bijection\_S4}, \isa{agl2\_rejection\_uniform\_S4}, and \isa{agl2\_bilinear\_indicator\_exact}.
(b)~By induction on $s$, if $(y_0,\dots,y_{s-1})$ is uniform over permutations of $(\alpha_0,\dots,\alpha_{s-1})$ and
$h^{(s)} = e_{J}$ with $J \sim U(\{0,\dots,s\})$ independent of prior kept draws (conditioning $\lceil\log_2(s+1)\rceil$
uniform bits on the event $J \le s$), the update sets $y_s = y_J$ (or $\alpha_s$ if $J = s$) and $y_J = \alpha_s$, which
is the standard inside-out bijection $S_s \times \{0,\dots,s\} \to S_{s+1}$. Since $y_i \in \{\alpha_0,\dots,\alpha_{B-1}\}$,
$L_k(y_i) = \mathbf{1}[y_i = \alpha_k]$.
\end{proof}

\subsection{The channel to senders}\label{app:channel}

\begin{cor}[real sender channel]\label{cor:channel}
Replacing the ideal sender channels of Theorem~\ref{thm:protocol} by the Merkle-bound ML-KEM hash-pad channel of
Section~\ref{sec:protocol} preserves Theorem~\ref{thm:protocol}, without erasures, against polynomial-time adversaries
making $q$ classical random-oracle queries and $q_f$ forged replies, adding error $\sum
\mathrm{Adv}^{\mathrm{ind\text{-}cca}}_{\mathrm{KEM}} + q/2^{256} + q_f/2^{128} + \mathrm{Adv}^{\mathrm{cr}}_{\mathrm{tree}}
+ \sum \mathrm{Adv}^{\mathrm{euf}}_{\mathrm{OTS}}$ plus KEM decryption errors.
\end{cor}

\begin{proof}
Call an honest sender--validator pair $(i, j)$ \emph{exposed} once either party is corrupted. Up to
$\mathrm{Adv}^{\mathrm{cr}}_{\mathrm{tree}}$ and $\sum \mathrm{Adv}^{\mathrm{euf}}_{\mathrm{OTS}}$, honest validator $j$
answers only sender $i$'s committed ciphertext $\mathit{ct}_{ij}$ for slot $i$ (each leaf binds session, slot, and $j$),
and slot $i$ accepts only sender $i$'s signed masked input. For each unexposed pair $(i, j)$, an IND-CCA reduction
embedding $(pk^*, ct^*, k^*)$ (answering corrupt-sender ciphertexts via its decapsulation oracle, where cross-slot
replays carry distinct contexts) bounds the probability \emph{bad} of querying $H$ or $H'$ on $(k^*, \cdot, ct^*)$ prior
to exposure by $\mathrm{Adv}^{\mathrm{ind\text{-}cca}}_{\mathrm{KEM}} + q_{ij}/2^{256}$. Off \emph{bad}, forged replies
pass sender $i$'s 16-byte tag check with probability $\le q_f/2^{128}$, and unexposed masked shares and tags are uniform
strings independent of $\sh{r_i}_j$; on exposure, the simulator programs $H(\mathit{ss}_{ij}, \mathit{ctx},
\mathit{ct}_{ij}) := \mathit{body}_{ij} \oplus \sh{r_i}_j$ while leaving the body-only tag $H'$ untouched.
\end{proof}

\section{Secondary material}\label{app:secondary}

\subsection{Radix passes only (conditional)}\label{app:conj}

For repeated relabelled butterfly passes ($B = 2$), the pair term decays by $2^{-31.5}$ per pass at $M = 4{,}096$ ($2^{-34}$
for radix-16 passes), so pairs alone mix in four passes. The naive inequality $b_\lambda \le c_2(\lambda)^L$ holds at
$M = 8$ but fails for every $M = 2^L \ge 16$ at $\lambda = (2^{M/2})$, where $b_\lambda/c_2(\lambda)^L =
(\mathrm{Cat}(M/2)/2^{M/2})^{L-1}$.

\begin{conj}\label{conj:pass}
For the butterfly pass on $M = 2^L$, $b_\lambda \le \max(c_2(\lambda), 2^{-M/2})^L$ for every $\lambda \vdash M$.
\end{conj}

Verified across all shapes at $M = 8$ and two-row, $j = 3$, and $(2^8)$ shapes at $M = 16$, Conjecture~\ref{conj:pass}
would give $5$ passes ($60$ layers) for $2^{-40}$ at $M = 4{,}096$; the implementation refuses passes-only schedules for
proved targets. OpenAI's tensor-density preprint~\cite{openai2026signed} bounds $f_\lambda\operatorname{Tr}((B^*B)^r)$
for $B = \hat\nu_B(\lambda)$ and an unspecified constant $r$; by Jensen's inequality $f_\lambda^2 b_\lambda^r \le
f_\lambda\operatorname{Tr}((B^*B)^r)$, and its operator-norm step $\lVert B\rVert_{\mathrm{op}}^{2r} \le f_\lambda^{-1/2}$
implies $\E_\tau\chi^2_\tau \to 0$ after $6r$ relabelled passes as $M \to \infty$, without explicit constants, rates, or
verification here.

\subsection{Exact rational and numerical checks (computed)}\label{app:checks}

Theorem~\ref{thm:identity} matches exact group convolution on $S_M$ for $(M, B) \in \{(4,2),(6,2),(6,3),(8,2),(8,4),(9,3)\}$
(e.g., $\E_\tau\chi^2_\tau = 54$ at $M = 9, B = 3, R = 2$ over all $280$ partitions). Lemmas~\ref{lem:c}--\ref{lem:refine}
were checked against exact Kostka numbers on all partitions across $30$ pairs $(M, B)$ up to $M = 32$ ($8{,}349$ shapes),
including all $1{,}467$ skew pairs up to $13$ cells for Okounkov--Olshanski's formula in Lemma~\ref{lem:seq}.
Lemma~\ref{lem:pass}(c) matches layer-by-layer Markov triple multiplication to $10^{-15}$ across nine mixed-radix
patterns (\texttt{pass3.out}), and \texttt{block\_bound.py} computes all Table~\ref{tab:layers} counts from exact-integer
logarithms.

\subsection{Block-size cost model and \texorpdfstring{$n = 1{,}000$}{n = 1,000} validators}\label{app:thousand}

Table~\ref{tab:blockmodel} evaluates $B \in \{2, 4, 8, 16, 32, 64\}$ at $M = 4{,}096, n = 100, t = 33$ from the
implementation's measured unit costs ($0.99$ elements/sharing, $1.49$/double sharing, $1.66$/degree-$2t$ opening,
$3.1$/coin, $2.05$/systematic online opening, plus $608\B$ WOTS+C roots per offline round). At $B = 2$ and $B = 4$ the
model reproduces the measured totals within $0.8\MB$ ($28.1$ vs.\ $28.0\MB$; $22.3\MB$ at $30$ layers vs.\ $23.1\MB$
measured with Chernoff candidate padding at $29$ layers). At $B = 16$, online bandwidth drops to $4.14\MB$ in $51$
steps ($22.9\MB$ total; $564.8\MB$ vs.\ $1{,}181.9\MB$ for 1,500-byte cells).

\begin{table}[t]
\centering\footnotesize\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Block \& sampler & $R$ & steps & prep. & +roots & online & total & 1.5\kB{} \\
\midrule
$B{=}2$ switches & 61 & 189 & 17.1 & 0.0 & 8.8 & 28.1 & 1,182 \\
$B{=}4$ affine $\mathrm{AGL}$ & 30 & 96 & 13.5 & 0.2 & 6.5 & 22.3 & 878 \\
$B{=}8$ Fisher--Yates & 20 & 66 & 13.3 & 1.4 & 5.1 & 21.9 & 692 \\
$B{=}16$ Fisher--Yates & \textbf{15} & \textbf{51} & 14.2 & 2.5 & \textbf{4.1} & \textbf{22.9} & \textbf{565} \\
$B{=}32$ Fisher--Yates & 13 & 45 & 18.0 & 4.7 & 3.7 & 28.4 & 508 \\
$B{=}64$ Fisher--Yates & 10 & 36 & 24.7 & 8.7 & 3.0 & 38.4 & 423 \\
\bottomrule
\end{tabular}
\caption{Unit-cost model (\MB/validator, $M = 4{,}096, n = 100, 2^{-40}$, systematic) for 32-byte items and total \MB{}
for 1,500-byte cells (\texttt{05-block-shuffle-cost.out}; $B = 4$ shown at 30 layers prior to Lemma~\ref{lem:pass}(c),
measured at 29 layers as $23.1\MB$ / $93$ steps in Table~\ref{tab:cost}).}\label{tab:blockmodel}
\end{table}

\para{One thousand validators (measured at $B = 2$).} At $n = 1{,}000, t = 333$ over $\GF(2^{10})$ ($26$ elements per
32-byte item), one full systematic $B = 2$ run sent $13.6\MB$ online in $189$ steps ($3.3\MB$ of which is the all-to-all
Step-3 check) and $20.0\MB$ of preprocessing shares/openings. Executed in $12$ memory-bounded parts ($114.7\MB$ of KEM
ciphertexts and roots across $12$ parts, $9.6\MB$ restated for one part, confirmed on a 1-part 6-layer run), single-part
preprocessing is $29.6\MB$ and total traffic is $52.6\MB$ ($9.3\MB$ setup; $\approx 27\MB$ online for full
reconstruction). Because each extra offline round broadcasts a $608\B$ WOTS+C root to $999$ peers ($0.6\MB$/round),
9-round $B = 4$ scales to $\approx 47\MB$ in $93$ steps, whereas 47-round Fisher--Yates $B = 16$ adds $\approx 24\MB$ of
roots ($\approx 67\MB$ total).

\subsection{Other settings at \texorpdfstring{$n = 100$}{n = 100} and mix-nets}\label{app:settings}\label{app:mixnet}

At $n = 100$ ($B = 2$), 24-byte items send $21.7\MB$ total; replacing online MACs by per-step ML-DSA-65 signatures under
full reconstruction sends $67.2\MB$ online ($41.7\MB$ signatures), yielding third-party transferable fault evidence. One
identified preprocessing fault doubles offline traffic to $36.1\MB$ at $B = 2$ (from $18.0\MB$) and to $31.4\MB$ at
$B = 4$ (from $15.6\MB$, measured in \texttt{n100-blocks.out}). Senders post $2.9\MB$ in total on the public log ($68\B$
reservation plus $644\B$ signed masked input per slot). In Karuta's lattice mix-net~\cite{kimura2026karuta}, each server
posts $11.8\kB$ ciphertext and $23.0\kB$ shuffle proof per item ($143\MB$ for $4{,}096$ items), requiring $t + 1 = 34$
sequential servers and $4.8\,$GB of public data at $n = 100$.

\subsection{Random switching networks of logarithmic depth}\label{app:logdepth}

Czumaj~\cite{czumaj2015random} proved $(1 - \varepsilon)M$-element mixing for random logarithmic-depth switching
networks ($B = 2$, schedule $U_2$) and conjectured full $M$-element mixing. Combining the proof of Bernstein's
Theorem~17~\cite{bernstein2016random} ($\frac14\sum_{\lambda\ne(M)} f_\lambda^2 c_2(\lambda)^{2t} \le e^{-c}$ at
$t = \log_{4/3} M + c/\ln(4/3)$ for $M \ge 4\cdot 10^5$) with Theorem~\ref{thm:identity} and Markov concentration
(\isa{almost\_every\_schedule\_mixes}) yields the conjecture; Proposition~\ref{prop:elementary} gives an elementary
all-$M$ proof whose three-regime sum is machine-checked in \isa{Shuffle\_Mixing}.

\begin{cor}\label{cor:czumaj}
For $M$ large enough ($\approx 4\cdot 10^5$), all but an $M^{-c_2}$ fraction of depth-$R$ matching networks with
$R \ge 2(1 + 2c_1 + 2c_2)\log_{4/3} M$ satisfy $\TV(P_\tau, U) \le M^{-c_1}$ on all $M$ elements.
\end{cor}

\begin{prop}[three-regime sum \isa{proposition\_13\_three\_regime\_sum}]\label{prop:elementary}
For every even $M \ge 8$, $s \ge 0$, and $R \ge 150(\log_2 M + s)$ uniform public matchings, $\E_\tau\chi^2_\tau \le
2^{-2s}$; hence all but a $\frac12 M^{-c_2}$ fraction of networks of depth $150(1 + c_1 + c_2)\log_2 M$ lie within
$M^{-c_1}$ of uniform on all $M$ elements.
\end{prop}

\begin{proof}
At $j = 1$, $(M-1)^2 c_2((M-1,1))^R \le (M-1)^2 2^{-R}$. For $2 \le j \le m/2$, $d$ matched pairs inside a uniform
$j$-subset satisfy $T_2(m, j)/\binom{M}{j} = 2^{-j}\E[4^d] \le 2^{-j} e^{3j/8}$ and $N(M, j, j) \ge \frac23\binom{M}{j}$,
so Lemmas~\ref{lem:first} and~\ref{lem:mass} give $c_2(\lambda) \le 2^{-j/7}$ and sum $\le \sum_{j=2}^{\lfloor M/4\rfloor}
(M^2 2^{-R/7})^j$. For $j > m/2$ ($\lambda_1 < 3M/4$), Lemma~\ref{lem:seq} gives factor $\le 13/14$ on the $\ge M/16$
steps $k \in [7M/8, M]$, so $c_2(\lambda) \le (13/14)^{M/16} \le 2^{-M/150}$ (\isa{thirteen\_fourteenths\_150}) and mass
$\le M!\,2^{-MR/150}$. That the sum of these three terms is $\le 2^{-2s}$ for all $M \ge 8$ and $R \ge 150(\log_2 M + s)$
is proved in \isa{proposition\_13\_three\_regime\_sum}, and \isa{almost\_every\_schedule\_mixes} gives the tail.
\end{proof}